\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage{tikz}
\usepackage[section]{placeins}
\usepackage[colorlinks,allcolors=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A polynomial exponent for maximum weight independent set of rectangles},pdfauthor={Klaus Jansen}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\polishe}{e\kern-.075em\smash{\tikz[baseline=0pt,x=1em,y=1em]\draw[line width=.038em,line cap=round] (0,.025) .. controls (-.175,-.06) and (-.135,-.25) .. (.02,-.147);}\kern-.101em}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\intr}{\mathrm{int}}
\newcommand{\Holes}{\mathcal H}
\newcommand{\core}{\mathrm{core}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\floorD}{\mathcal D}
\title{A polynomial exponent for maximum weight\\ independent set of rectangles}
\author{Klaus Jansen\\[2pt]\normalsize University of Kiel}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Given \(n\) axis-parallel rectangles with nonnegative weights, we seek a pairwise disjoint subfamily of maximum total weight. We present a deterministic approximation scheme with guarantee \(1-\varepsilon\) and running time \(|I|^{O(1)}n^{O(p^3)}\), where \(p=\lceil 1/\varepsilon\rceil\) and \(|I|\) is the binary input length. The rectangles may have arbitrary aspect ratios.

The main result is a reduction. If disjoint axis-parallel segments admit a dissection of complexity \(B\) isolating all but a \(1/(100p)\) fraction, then the exponent for weighted rectangles is \(O(p(1+\log B)^2)\). Basu Roy's segment dissection theorem supplies \(B=2^{O(p)}\). The algorithm uses progressively coarser grids. In the proof, a sequence of subdivisions can have intermediate regions too complicated to store. We show how to reach the prescribed final regions in a different order while controlling both the number of corners and the total lost weight.
\end{abstract}

\paragraph{How to read the paper.}
Section~\ref{intro} explains the exponent. Section~\ref{sec:dp} gives the computation, including a four-rectangle example. A first reading can end at Section~\ref{sec:first}, which proves a bound without a dissection theorem. For the polynomial exponent, read Sections~\ref{poly}--\ref{finish} using Definition~\ref{property}. We derive the required geometric bound from Basu Roy's theorem in Section~\ref{intro}. Section~\ref{stack} describes when a small optimum makes the computation faster.

\bigskip
\noindent\textbf{Notation for the two algorithms}\par\smallskip
\noindent The subscript \(i\) refers to a grid level. A position specifies which of the \(2^i\) calls at that level is meant. A single position can occur in many branches.
\begin{center}\small
\begin{tabular}{@{}p{.17\linewidth}p{.62\linewidth}r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
\(p,B\) & Inverse accuracy rounded up, and segment complexity & \ref{intro}\\
\(D,\Holes\) & Closed mask and list of exclusions & \ref{sec:dp}\\
\(E(X),A(X)\) & Feasible open region and larger family used in the scan & \ref{sec:dp}\\
\(F(A)\) & Computable upper bound for the packing weight in \(A\) & \ref{sec:dp}\\
\(d_i,T\) & Length parameter at level \(i\), and last level & \ref{sec:dp}\\
\(k_i,b\) & Bounds on mask turns and number of exclusions & \ref{sec:dp}\\
\(W\) & Weight still to be assigned at a comparison step & \ref{ordinary}\\
\(q,k,D_*\) & \(2^T,k_T,d_T\) in the shorter hierarchy & \ref{poly}\\
\(u_A,v_A\) & Endpoint weight threshold and combined strip bound & \ref{segments}\\
\(t,\alpha\) & Supplied cardinality bound and maximum packing size & \ref{stack}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\section{Introduction}\label{intro}
Suppose we want to cut a rectangular map into two parts. A label crossing the cut cannot be left to either part without telling the other part which space is occupied. There are two simple choices. We can give up its weight, or we can select the label now and exclude it from both subproblems. Both choices are expensive when repeated. This paper studies how to combine them.

\paragraph{Problem and computational model.}
The input is an indexed family \(\mathcal R\) of \(n\) closed axis-parallel rectangles with rational coordinates and nonnegative rational weights \(w(R)\). A \emph{packing} is a pairwise disjoint subfamily. We count boundary contact as intersection. Section~\ref{sec:dp} also treats interior disjointness for rectangles of positive area. Write \(w(S)=\sum_{R\in S}w(R)\) and let \(\OPT(A)\) be the largest weight of a packing in \(A\). Put \(\OPT=\OPT(\mathcal R)\). The intersection graph has one vertex per rectangle and an edge per intersecting pair. A packing is an independent set in this graph. We are given the geometric representation.

For \(0<\varepsilon<1\) set \(p=\lceil 1/\varepsilon\rceil\). We use \(1/p\le\varepsilon\) for the error analysis and \(p<2/\varepsilon\) for the time analysis. The algorithm takes \(p\) in binary, or computes it from a positive rational \(\varepsilon\). We measure bit operations. The length \(|I|\) includes the accuracy and any additional integer parameters specified in a theorem. The letter \(n\) always counts the original rectangles. We handle \(n<2\) directly and use base-two logarithms, except for \(\ln\). Unless indicated otherwise, constants are absolute. No bound on aspect ratios or on weight ratios is assumed.

\subsection{Results}
\begin{theorem}[Weighted rectangles]\label{cubic}
There is a deterministic \((1-\varepsilon)\)-approximation for maximum weight independent set of axis-parallel rectangles in time
\[
                        |I|^{O(1)} n^{O(p^3)} .
\]
\end{theorem}

Theorem~\ref{cubic} concerns the exponent of the original input size. For example, an exponent proportional to \(p^3\) still gives a polynomial for each fixed accuracy. A bound that includes \(\log\log n\) in the exponent need not have this property. We establish the latter kind of bound first because it needs less geometry.

\begin{theorem}[The full hierarchy of grids]\label{main}
There is a deterministic algorithm returning a packing of weight at least \((1-1/p)\OPT\) in time
\[
          |I|^{O(1)} n^{O\left(p(1+\log p+(\log\log n)^2)\right)} .
\]
\end{theorem}
For example, the exponent is \(O(p(1+\log p)^2)\) when \(n\le 2^{p^c}\) for a fixed \(c\), with a constant depending on \(c\). At fixed \(p\) the exponent still grows with \(n\). To stop the hierarchy early we use a geometric assertion. We specify it here so that the two parts of the argument can be checked separately.

\begin{definition}[Segment property]\label{property}
An orthogonal region is a finite union of closed axis-parallel rectangles of positive area. We use closures of two-dimensional parts in subdivisions. Boundary sides are counted between successive turns, with separate incidences at a diagonal contact. A dissection is a finite rooted tree of regions. The root is a rectangular frame. The children cover their parent and have pairwise disjoint interiors. The complexity is the maximum, over the nodes, of the number of sides of the node plus the sum of the numbers of sides of its children.

For integers \(B\ge p\) write \(\mathcal S(p,B)\) if the following holds for every finite family of \(N\) disjoint closed axis-parallel segments of positive length strictly inside a frame, no two on a common supporting line. There is a dissection of complexity at most \(B\) in which at least \((1-1/(100p))N\) segments are strictly inside pairwise distinct leaves.
\end{definition}

\begin{theorem}[From segment dissections to weighted packings]\label{polytheorem}
For every \(p\ge2\) and every \(B\ge p\) satisfying \(\mathcal S(p,B)\), a deterministic algorithm given \(I\) and the integer \(B\) returns a packing of weight at least \((1-1/p)\OPT\) in time
\[
                  |I|^{O(1)} n^{O(p(1+\log B)^2)} .
\]
It needs neither a dissection nor a packing as part of the input.
\end{theorem}

\paragraph{The geometric input.}
We use the following consequence of Basu Roy's segment dissection theorem. We include the parameter conversion because the error in the segment problem is charged three times in the weighted reduction.

\begin{lemma}[Consequence of Basu Roy~{\cite[Theorem~2]{BR}}]\label{segmentbound}
For every integer \(p\ge2\), the property \(\mathcal S(p,2^{cp})\) holds for an absolute positive integer \(c\).
\end{lemma}
\begin{proof}
Basu Roy~\cite[Section~1.3, Theorem~2]{BR} considers disjoint closed axis-parallel segments of positive length strictly inside a rectangular frame, with distinct supporting lines for parallel segments. His segment regions are finite unions of positive-area grid rectangles. His convention of counting both turns at a diagonal contact agrees with Definition~\ref{property}. A step counts the sides of the parent and of all children together, and a leaf counts its own sides. Isolation is an injection into the leaves with strict containment. Thus neither a change of regions nor a conversion of the dissection tree is needed.

For an integer \(j\ge3\), the theorem loses at most \(1/(64j)\) of the segments and gives complexity at most \(2^{156\,545\,928j}\). Taking \(j=2p\) gives
\[
  \frac{1}{64j}=\frac{1}{128p}\le\frac{1}{100p},
  \qquad B=2^{cp},\qquad c=313\,091\,856 .
\]
This choice has \(B\ge p\). An empty family needs only the root.
\end{proof}
The transfer theorem uses only the existence of this dissection. In particular it imposes no bound on the depth and does not require the cuts to follow a prescribed grid. Substitution gives \(p(1+\log B)^2=O(p^3)\).

The algorithm can use information about the cardinality of an optimum. There can be several optima, with very different cardinalities. Define \(\alpha\) as the maximum cardinality of any packing in the original instance, ignoring the weights.
\begin{theorem}[A small optimum]\label{smallopt}
Let \(2\le t\le n\) be a supplied integer. Suppose some packing attaining \(\OPT\) contains at most \(t\) members. A deterministic algorithm returns a packing of weight at least \((1-1/p)\OPT\) in time
\begin{equation}\label{tbound}
                  |I|^{O(1)} n^{O(p)}\,t^{O(p^3)} .
\end{equation}
Without the segment argument the corresponding time is
\begin{equation}\label{tboundq}
           |I|^{O(1)}n^{O(p)}t^{O\left(p(1+\log p+(\log\log t)^2)\right)} .
\end{equation}
Without a supplied bound, one can replace \(t\) by \(\max\{2,\alpha\}\) in these time bounds. The output need not have cardinality at most \(t\).
\end{theorem}
In particular the first estimate gives \(n^{O(p)}\) times a polynomial bit factor for \(\alpha\le n^{1/p^2}\). The second can be better even when the geometric result is available.

\subsection{Related work}

\paragraph{Polynomial-time approximations.}
For unit weights, Mitchell~\cite{Mitchell} obtained a constant-factor approximation and G\'alvez et al.~\cite{Galvez} obtained a factor of \(2+\varepsilon\). For arbitrary weights, Chalermsook and Walczak~\cite{CW} gave an \(O(\log\log n)\)-approximation. In a December 2026 preprint, Gajjala, Raman and Ray~\cite{GRR} give a deterministic \(2+\varepsilon\) approximation for arbitrary weights. Here a factor \(\rho\ge1\) means a returned weight of at least \(\OPT/\rho\).

\paragraph{Approximation schemes.}
Adamaszek and Wiese~\cite{AW} gave a quasi-polynomial time approximation scheme for weighted rectangles. They describe a subproblem by an orthogonal polygon and enumerate subdivisions, charging rectangles cut by the new boundaries. Keeping all coordinates on the input grid makes the degree of the running time depend on the number of sides. Chuzhoy and Ene~\cite{CE} obtained \(n^{O((p\log\log n)^4)}\) time for the cardinality problem using several resolutions. Their construction allows more boundary pieces when fewer coordinates are available. For weighted rectangles, the number of objects met by a boundary need not estimate its weight.

The parameterized scheme of Cslovjecsek, Pilipczuk and W\polishe{}grzycki~\cite{CPW} compares with the best packing of at most \(t\) rectangles in time \(2^{O(t\log(tp))} n^{O(p)}\). Their benchmark remains meaningful even when an unrestricted optimum needs many more rectangles. The hypothesis of Theorem~\ref{smallopt} instead concerns the cardinality of an unrestricted optimum. Under this hypothesis~\eqref{tbound} is polynomial in \(t\) for fixed \(p\).

\paragraph{Running times for unrestricted weighted rectangles.}
Table~\ref{tab:ptas} compares the two December 2026 HexagonMath preprints with the algorithm of this paper. Each row fixes the geometric result used in the analysis. Reading across a row shows the effect of changing the algorithm while keeping the same segment bound. Reading down the last column shows the additional gain from the improved geometry.

\begin{table}[htbp]
\centering
\caption{Deterministic PTASs for weighted axis-parallel rectangles, with \(p=\lceil 1/\varepsilon\rceil\). Both time columns omit a factor of \(|I|^{O(1)}\). The last column gives the bounds of this paper.}
\label{tab:ptas}
\small
\renewcommand{\arraystretch}{1.45}
\setlength{\tabcolsep}{5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Source of geometry & Segment bound & Original PTAS & This paper\\[-2pt]
 & \(B\) & Running time & Theorem~\ref{polytheorem}\\
\midrule
Kisfaludi-Bak~\cite{K} & \(2^{O(p\log p)}\) & \(n^{2^{O(p\log p)}}\) & \(n^{O(p^3\log^2 p)}\)\\
Basu Roy~\cite{BR} & \(2^{O(p)}\) & \(n^{2^{O(p)}}\) & \(\boldsymbol{n^{O(p^3)}}\)\\
\bottomrule
\end{tabular*}
\end{table}

Kisfaludi-Bak~\cite[Theorem~1.1 and Lemma~3.1]{K} obtains the first row's original running time by enumerating regions on the full input grid. Basu Roy~\cite[Theorems~1 and~2]{BR} keeps that dynamic program and coordinates the orders of segments across several versions. This reduces the exponent of \(n\) from \(2^{O(p\log p)}\) to \(2^{O(p)}\). Rational weights can be converted to integer weights by multiplying by the product of their denominators. Its bit length is at most the sum of their bit lengths.

For the first row use segment loss \(1/(100p)\) in Kisfaludi-Bak's Lemma~3.1. Lemma~\ref{segmentbound} gives the second row. Both choices concern the analysis only.

The improvement in the last column comes from the dependence on \(B\). Describing \(B\) sides on the input grid can take \(O(B\log n)\) bits. Our algorithm avoids enumerating all these sides together. Theorem~\ref{polytheorem} gives exponent \(O(p(1+\log B)^2)\). Even the earlier segment bound therefore gives a polynomial exponent in \(p\). With the improved bound the exponent becomes \(O(p^3)\).

\subsection{How to avoid enumerating the dissection}
Fix an optimum for the analysis. We briefly follow one of its rectangles. When we divide a region, we can leave the rectangle to a child, record its identity and take its weight now, or discard it. If we take it now, its true position remains forbidden wherever that position is still relevant. Only an inner rectangle on grid lines, its \emph{core}, is needed to reconstruct an old grid. Keeping this distinction saves indices along the recursion.

At a separator we pay for light rectangles by the total weight of the cells cut. A second expense comes from rectangles which are too heavy for this estimate. Repeatedly paying for the same large weight would spoil the bound. We therefore truncate the weights at a fixed rank and balance the sum of their squares. The square root of the resulting sum decreases geometrically on the path followed by each rectangle. This yields a bound on the total expense, also for very unequal weights.

The last step is to stop the hierarchy after \(O(1+\log B)\) levels. We first specify which rectangles are to reach which regions in a comparison computation. Some intermediate regions have too many corners for the table. To replace the cuts, we use three disjoint segments for each rectangle, extended where the endpoints of many rectangles accumulate. A single segment dissection for all levels then supplies short cuts after rounding to each grid. These cuts let us reach the prescribed final regions in a different order. The algorithm guesses only regions that fit the table. Taking the best feasible transitions and following the recorded choices returns actual input rectangles.

\subsection{Where the two logarithms come from}
We give the calculation before the geometric details. A level numbers the resolution of the grid. A position is one occurrence of that level along a complete branch. At level \(i\) there are \(2^i\) positions. At one position the remaining parts of the chosen optimum are disjoint, so their weights sum to at most \(\OPT\). A typical subdivision of weight \(W\) with \(k_i\) permitted boundary turns loses a term of order \(W/k_i\). A second term for large weights is treated separately in Lemma~\ref{capped}.

Let \(T\) be the final level. Take \(k_i=2^iP\). The first loss, in units of \(\OPT\), is bounded up to constant factors by
\[
             \sum_{i=0}^T\frac{2^i}{k_i}=\frac{T+1}{P}.
\]
Thus we use \(P\) of order \(p(T+1)\). This explains one factor of \(T+1\).

At the same time the number of bits for a coordinate decreases. For a starting length \(d=O(\log n)\) the shorter hierarchy uses \(d_i=d/2^i\). A saved description uses \(O(k_i d_{i-1})=O(Pd)\) bits at a positive level. There can be one saved description per level. The total therefore has order at most \(p(T+1)^2\log n\), including the exact rectangle indices. Section~\ref{finish} verifies this estimate, with the small-input case handled separately. The geometric argument permits \(T=O(1+\log B)\). This explains the second factor.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Segment bound used in the transfer & Resulting exponent of \(n\)\\
\midrule
\(B=2^{O(p\log p)}\) & \(O(p^3(1+\log p)^2)\)\\
\(B=2^{O(p)}\) & \(O(p^3)\)\\
\(B=2^{O(\sqrt p)}\), if available & \(O(p^2)\)\\
\(B=p^{O(1)}\), if available & \(O(p(1+\log p)^2)\)\\
\bottomrule
\end{tabular}
\end{center}
The last two rows are implications of Theorem~\ref{polytheorem}. Neither stronger geometric bound is assumed in this paper.

\section{The algorithm}\label{sec:dp}
We first describe the computation without using an unknown packing. The two versions differ in the number of grid levels and in how many subdivisions they try at one level. The second version also uses an auxiliary region to choose additional lines. Every test of feasibility refers to the actual region.

\paragraph{What the algorithm knows.}
A table entry describes where a new rectangle may be placed and which grids the algorithm can use next. It does not contain an optimum. Whenever the proof follows an optimum, its purpose is to exhibit one legal sequence among the choices already enumerated. The distinction matters because a rectangle can be available in several trials but can be credited only once in the reconstructed packing.

\subsection{Preprocessing and regions}
If \(p>n\), inspect all subsets and return an optimum. This costs \(2^n|I|^{O(1)}\), which is within all the asserted bounds. Discard zero weights, returning the empty family if none remain. Let \(M\) be the largest remaining weight. Discard weights strictly below
\(\mu=M/(8pn)\). This loses at most \(n\mu=M/(8p)\le\OPT/(8p)\). The remaining weights are unchanged. In particular every nonempty packing has weight at least \(\mu\), and the starting weight is at most \(nM\).

Replace endpoints on each axis by distinct ranks in increasing order, putting starts before ends at a tie. This preserves the graph and gives positive areas, even for an original point or line segment. For positive-area inputs under the convention of interior disjointness put ends before starts at a tie instead. All overlaps on both axes then correspond to positive overlaps before ranking, and we can continue with closed disjointness. Use a frame strictly containing all rectangles. Between consecutive endpoint ranks put a pair of distinct parallel lines, called a bundle. Include the frame sides as permanent lines. A grid uses whole bundles on each axis. Thus it has either no line or at least two lines in the interior of a given input projection. The full grid uses every bundle.

\paragraph{Masks and exclusions.}
A mask \(D\) is a union of closed elementary grid cells. Its complexity \(a(D)\) counts right-angle turns, counting two at a diagonal contact. At a grid vertex the number of turns is one for one or three occupied quadrants, two for two opposite quadrants and zero otherwise. On a grid with at most \(m\) lines per axis, all masks of complexity at most \(k\) can be enumerated in \(m^{O(k)}\) polynomial-time trials. Indeed the maximal horizontal and vertical boundary segments, split at diagonal contacts, have \(O(k)\) endpoints. They determine the occupied cells by parity starting outside the frame.

A state uses a mask \(D\) and a list \(\Holes\) of pairwise disjoint input rectangles to exclude. Write
\[
 E(D,\Holes)=\intr D\setminus\bigcup_{H\in\Holes} H .
\]
The candidates are all remaining input rectangles contained in this open set. The invariant is that each \(H\) has a positive-area \emph{core} \(\core_G(H)\) contained in \(D\). This is the closed product of the intervals from the first to the last grid line inside its two projections. We do not require \(H\subseteq D\). This distinction allows a boundary to run through a rectangle whose identity is known.
A pair \(X=(D,\Holes)\) satisfying these requirements is a \emph{descriptor}. In addition to its open set we use the \emph{floor} \(\floorD_G(X)\), the closed union of all elementary cells of \(D\) outside the interiors of the excluded cores. Write \(A(X)\) for the remaining rectangles strictly inside this floor. A true candidate is in \(A(X)\). An object in \(A(X)\) can still meet the part of an exclusion outside its core. The set \(A(X)\) is used only for choosing lines. All choices of input rectangles for the solution use the true candidates.

\paragraph{Changing grids.}
To pass to a coarser grid, retain the bundles supporting \(D\) and those containing the extreme lines of each excluded core. To return to a finer grid \(G'\), add all \(\core_{G'}(H)\), \(H\in\Holes\), to \(D\). In both operations use the current list of exclusions. Lemma~\ref{transfer} will show that the open set is unchanged.

\subsection{A transition and a worked example}
At a transition try a list \(J\) of pairwise disjoint candidates to be selected immediately, and child descriptors \(X_1,\ldots,X_l\) on the current grid. Write \(E(X)=E(D,\Holes)\). Require
\begin{align}
 E(X_a)&\subseteq E(X) &&(1\le a\le l),\nonumber\\
 E(X_a)\cap E(X_{a'})&=\varnothing &&(a\ne a'),\label{legality}\\
 R\cap E(X_a)&=\varnothing &&(R\in J,\ 1\le a\le l).\nonumber
\end{align}
The first test passes all previously imposed exclusions to the part of the child where they still matter. The second allows independent choices in the children. The third reserves the space occupied by \(J\). The children need not cover the parent. A list with \(l=0\) ends the branch. All three tests are polynomial. Overlay the grid and the sides of the rectangles in the lists, testing a representative point of every two-dimensional cell, edge and vertex.

For example, consider the four rectangles in Figure~\ref{example}. We show their original coordinates, with the grid pulled back through the endpoint ordering. For \(p=2\) no positive weight in the example is discarded. On each axis put the two lines of each bundle one third and two thirds of the way across its gap. The line \(x=29/3\) lies in the bundle between 7 and 11. Use a grid retaining this bundle and the extreme lines of the core of \(R\). Select \(R\) now and split the frame at \(x=29/3\). To each closed half add the entire core of \(R\), and put \(R\) on both exclusion lists. Although the masks overlap, their open sets are disjoint. The left child can take \(A\), the right child can take \(B\), and neither can use \(C\). The transition gives \(9+5+6=20\). Using \(C\) in place of \(R\) would give \(19\). Since \(R\) and \(C\) intersect, the value \(20\) is optimal. During reconstruction we output \(R\) only at the parent.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.40cm,y=.35cm,font=\small]
\draw[gray] (0,0) rectangle (20,12);
\fill[teal!11] (1,1) rectangle (4,6);
\fill[teal!11] (15,5) rectangle (18,10);
\draw[thick,teal!70!black] (1,1) rectangle (4,6) node[midway] {\(A\)};
\draw[thick,teal!70!black] (15,5) rectangle (18,10) node[midway] {\(B\)};
\draw[thick,blue!70!black,fill=blue!6] (7,3) rectangle (13,8);
\fill[blue!25] (8.33333,3.33333) rectangle (12.3333,7.33333);
\draw[blue!65!black] (8.33333,3.33333) rectangle (12.3333,7.33333);
\draw[very thick,densely dashed,red!70!black] (6,4) rectangle (11,9);
\node at (6.55,7.2) {\(C\)};
\node at (11.7,5.7) {\(R\)};
\draw[densely dotted,very thick] (9.66667,-.35)--(9.66667,12.35);
\node[below] at (9.66667,-.35) {\(x=29/3\)};
\end{tikzpicture}\quad
\begin{tabular}{@{}cccc@{}}
\toprule
 & \(x\) & \(y\) & weight\\
\midrule
\(A\)&\([1,4]\)&\([1,6]\)&5\\
\(B\)&\([15,18]\)&\([5,10]\)&6\\
\(C\)&\([6,11]\)&\([4,9]\)&8\\
\(R\)&\([7,13]\)&\([3,8]\)&9\\
\bottomrule
\end{tabular}
\caption{An early selection. The shaded inner box is the core. The full rectangle \(R\) remains forbidden in both children.}\label{example}
\end{figure}

\paragraph{Why an exact identity can matter.}
In the example, the core of \(R\) begins at \(x=25/3\), while \(R\) begins at \(x=7\). A point such as \((8,5)\) lies inside \(R\) and outside the core. A small rectangle around that point would pass a test against the core alone. The entry must use \(R\) itself to check feasibility. The core suffices for a different operation, reconstructing the grid of a saved entry.
\subsection{Choosing a subgrid}
We need a computable upper bound for the weight that can be packed completely inside a narrow strip. For a family \(A\) choose a median of the horizontal center coordinates. Take the rectangles meeting the vertical line through this median. Their intersection graph is the interval graph of the vertical projections. Sort those intervals by right endpoint. If \(j(i)\) is the last earlier interval ending strictly before interval \(i\) starts, their optimum satisfies \(U_i=\max\{U_{i-1},w_i+U_{j(i)}\}\), with \(U_0=0\) and a missing predecessor having index zero. Solve the two remaining strict sides recursively and sum the three values. Denote the result by \(F(A)\), taking \(F(\varnothing)=0\). The result is a numerical upper bound. We never output the union used to compute it.

Given \(A=A(X)\), a threshold \(\theta>0\) and the caller's grid, do the following on each axis.
\begin{enumerate}
\item In increasing order of right endpoint, test successive prefixes of the current list. Find the first prefix \(P'\) with \(F(P')>\theta\). Test every prefix up to that point, since \(F\) need not be monotone. If none exists, end the scan.
\item Request the full-grid bundle just before the last right endpoint of \(P'\). Remove all rectangles starting before that bundle and repeat on the remaining list.
\item Replace each unavailable request by the nearest available bundle on either side, using the frame at the extremes. Retain the requested bundles that are available, the frame, the boundary lines of the mask and the extreme lines of the cores. Whenever a bundle line is retained, retain the entire bundle.
\end{enumerate}
For \(A=\varnothing\) skip the scan even when the displayed threshold is zero, keeping all required lines. Use the original family \(A\) again on the second axis. Ties in all algorithms are resolved by input index or coordinate order. For an empty \(A\) make no requests.

\subsection{The order of the calls}
Let \(d\) be the smallest power of two greater than \(\log(8pn^2)+1\). This is \(O(\log n)\) since \(p\le n\). It is large enough that \(d\) successive halvings reduce \(nM\) below \(\mu\). A level-\(i\) call, also called a phase, has a length parameter \(d_i=d/2^i\), an integer turn budget \(k_i\), and an exclusion budget \(b\). Set \(b=\lceil B_0p\rceil\) with a fixed sufficiently large integer \(B_0\). There are levels \(0,\ldots,T\).

Write \(\mathrm{push}_i,\mathrm{local}_i,\mathrm{pop}_i\) for entry, local transitions and return. The ordered list of instructions is
\begin{equation}\label{word}
\begin{aligned}
 W_T&=\mathrm{push}_T\ \mathrm{local}_T\ \mathrm{pop}_T,\\
 W_i&=\mathrm{push}_i\ W_{i+1}\ W_{i+1}\ \mathrm{local}_i\ \mathrm{pop}_i
                         &&(0\le i<T).
\end{aligned}
\end{equation}
The algorithm starts with \(W_0\), the full frame and no exclusions. The two occurrences of \(W_{i+1}\) follow each other on a branch. If the first produces several branches, \emph{each} continuation runs its own second call. For \(T=2\) the local levels on a complete branch are \(2,2,1,2,2,1,0\). There are \(2^i\) distinct positions of level \(i\). A return changes the grid on the part just reached. It never restores the old region.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=.72cm,font=\small]
\foreach \x/\y/\w/\s in {0/3/7/0,0/2/3/1,3/2/3/1,0/1/1/2,1/1/1/2,3/1/1/2,4/1/1/2}{
\draw[fill=teal!7] (\x,\y) rectangle ++(\w,.78);
\node at (\x+.5*\w,\y+.39) {\(W_{\s}\)};}
\foreach \x/\s in {0/2,1/2,2/1,3/2,4/2,5/1,6/0}{
\draw[fill=blue!7] (\x,0) rectangle ++(1,.75);
\node at (\x+.5,.375) {\(\s\)};}
\node[left] at (0,.375) {local level};
\end{tikzpicture}
\caption{The schedule for \(T=2\). Read the bottom row from left to right. At the fourth position the first level-one call has returned. Its region has changed, and the second level-one call starts with that new region.}\label{fig:word}
\end{figure}

\paragraph{The full hierarchy.}
For Theorem~\ref{main} take \(T=\log d\), \(P=\lceil A_0p\rceil\) and
\begin{align}
 k_i&=\left\lceil 2^iP\min\{T+1,\sqrt{d_i}\}\right\rceil,\qquad K=k_T=Pd,\label{fullk}\\
 R_i&=16pd L K^2 r^{2d_i+1},\qquad \theta_i(A)=F(A)/R_i,\qquad L=1+\lceil\log n\rceil .\label{fulltheta}
\end{align}
Here \(r\ge2\) bounds the number of children of an ordinary transition in Lemma~\ref{onestep}, and \(A_0\) is a sufficiently large integer relative to \(B_0\). We make at most one local transition per position. The minimum in~\eqref{fullk} reduces the cost of the finest descriptions of the masks, near the last level. The budgets satisfy \(k_i\le k_{i+1}\le2k_i\).

\paragraph{The shorter hierarchy.}
For Theorem~\ref{polytheorem} use the supplied \(B\). For Theorem~\ref{cubic} fix \(c\) as in Lemma~\ref{segmentbound} and use \(B=2^{cp}\). Only the order \(\log B=O(p)\) matters. Let \(q\) be the least power of two at least \(C_q B^{64}\). If \(d<q^{10}\), run the full hierarchy. Otherwise use
\begin{equation}\label{shortk}
 T=\log q,\quad H=1+\lceil\log(pq)\rceil,\quad P=\lceil A_0pH\rceil,\quad
 k_i=2^iP,\quad k=k_T,\quad D_*=d/q .
\end{equation}
At each entry try an additional, auxiliary descriptor on the auxiliary caller grid. We call it the \emph{reference descriptor}. At the root it is the frame. It has at most \(k_i\) turns and \(b\) exclusions, with the same core condition. No objective value is credited for it. It may be chosen afresh at each entry. Its purpose is to include lines that are useful for several different actual regions.

Make the reference grid first using its own floor family \(A\), caller grid and threshold \(\theta_i(A)=F(A)2^{-C_1 d_i}\). On each axis fix a balanced binary search tree of the full-grid bundles in coordinate order, using recursive medians. Include all ancestors of each retained reference bundle. This is possible since the reference caller already has that property. Construct the actual grid from its own floor family \(A'\) and actual caller with threshold \(F(A')2^{-C_4 d_i}\). Add the new reference grid to it. The actual caller contains the reference caller by induction. Hence we still use a subgrid of the actual caller. Allow up to \(2^{C_6 d_i}\) local transitions per branch at this position.

\subsection{The table, the choice of a transition and the output}
A table entry stores the position in~\eqref{word}, the remaining local counter when applicable, the current descriptor \(X\) with exact indices, and a stack \(\mathcal S\) of saved entry data. Each saved entry uses the mask and the four extreme grid coordinates of each exclusion core. In the shorter hierarchy it does this for both descriptors. These data reconstruct all grids by starting with the full grid and proceeding down the stack. They determine the floor and therefore every request made by the scan.

A value is the greatest additional weight obtainable by the permitted continuations. The program always permits termination with zero or a heaviest true candidate. To simplify the enumeration use a fixed integer \(C_{\rm loc}\) for the local bounds. At level \(i\) enumerate at most \(C_{\rm loc}\) children, at most \(C_{\rm loc}b\) immediate selections and at most \(C_{\rm loc}k_i\) turns and \(C_{\rm loc}b\) exclusions per current or trial descriptor. Entry and return have the smaller bounds \(k_i,b\). We choose \(C_{\rm loc}\ge\max\{2,r\}\) large enough for the subdivision and return steps in Section~\ref{finish}.
\begin{enumerate}
\item At a push check the entry budgets and core conditions. Try the reference choices when needed, save the entry data and generate the grids. Advance on the new actual grid. Take the maximum over accepted choices.
\item When first reaching a local position set its counter to the bound just specified. If the remaining counter \(c\) is positive, try all tuples satisfying~\eqref{legality} and the local bounds. For each such tuple use
\[
             w(J)+\sum_{a=1}^l V(\mathrm{local}_i,c-1,X_a,\mathcal S).
\]
Also try advancing to the pop without a further transition, even at \(c=0\). Use the largest permitted value, including the termination options.
\item At a pop add the refined cores of the current exclusions to the mask. Test the return budgets. If they hold, remove the saved entry from the stack and advance. Ignore a failed trial. Beyond the last instruction only termination is possible.
\end{enumerate}
Evaluate a state only once, storing a maximizing choice. To reconstruct, start at the initial state, output each immediate list \(J\) once, and visit all the indicated children. Finally replace the ranks by the original rectangle indices.

\paragraph{Algorithm 1 in brief.}
\begin{enumerate}
\item Read the geometric input and the accuracy. Solve the trivial cases, discard the very small weights and rank the endpoints.
\item Select the full or shorter hierarchy. The former needs no segment result. Use~\eqref{word} to index the calls.
\item At entry scan for lines, at local instructions maximize over feasible tuples, and at exit refine the current cores. Reject only the trial violating the specified tests.
\item Return the packing obtained from the maximizing choices. All remaining constructions, including samples, the two comparison trees and the segment dissection, are used only in the analysis.
\end{enumerate}
The constants in the bounds are fixed independently of \(n,p\). Section~\ref{constants} gives the order of their choices. The counters and coordinates can be manipulated with integers and rational comparisons, including ceilings of square roots in~\eqref{fullk} by squaring.

\section{Feasibility and the number of lines}\label{basic}
We first start with any choices the algorithm has made and verify that the output is admissible. Then we give bounds used in the other direction, where we start with an optimum and exhibit choices in the table.

\begin{lemma}[Changing grids]\label{transfer}
On passing to a subgrid, keep the supporting lines of the mask and the extreme bundles of each exclusion core. This preserves the invariant without changing the open set. On passing to a finer grid \(G'\), replace \(D\) by
\[
 D'=D\cup\bigcup_{H\in\Holes}\core_{G'}(H).
\]
The open set is unchanged and \(a(D')\le C_0(a(D)+|\Holes|)\) for an absolute constant \(C_0\).
\end{lemma}
\begin{proof}
Retaining these lines leaves every core unchanged on coarsening. Refinement adds closed subsets of the interiors of the excluded rectangles. Off these rectangles the two masks agree in a neighborhood of each point.

For the complexity, consider any new core \(Q\) and its old core \(Q_0\). Each old grid line meeting \(Q\) has its corresponding coordinate in the closed projection of \(Q_0\). An old vertical boundary segment crossing a horizontal side of \(Q\) transversely, with \(x\) strictly between the two vertical sides of \(Q_0\), must end inside \(Q\) or on its boundary. Otherwise it would enter \(\intr Q_0\subseteq\intr D\). Such endpoints are charged only a constant number of times since the new cores are disjoint. At the two extreme old lines there are at most four crossing positions per core. The horizontal case is identical. A turn at a collinear contact requires a segment endpoint. Adding the old turns and the four corners per new core proves the bound, also for diagonal contacts.
\end{proof}
\begin{lemma}[From table entries to a packing]\label{sound}
Every value in a reachable state is attained by a packing of true candidates in that state. Reconstruction incurs no loss.
\end{lemma}
\begin{proof}
Order states by the number of positions left, then by the remaining local counter. Every continuation decreases this pair lexicographically. At termination the assertion is immediate. At a push or pop the open set is unchanged by Lemma~\ref{transfer}. At a transition the child packings are pairwise disjoint and avoid every immediate selection by~\eqref{legality}. Their weights therefore add, and the union stays in the parent's open set. Induction proves the assertion. This argument allows arbitrary reference choices. Two histories yielding the same saved data and the same current descriptor have the same continuation rules. A forgotten index can influence a continuation only via a current exclusion or through the current open set already being smaller. The grid calculation uses no forgotten index.
\end{proof}

\paragraph{Why the current identities are different.}
Consider an axis on which the only two interior grid lines are at \(100\) and \(110\). Use this grid on both axes with frame \([0,210]^2\). The two possible exclusions \([92,117]^2\) and \([53,158]^2\) have the same core \([100,110]^2\). The candidate \([121,125]\times[84,88]\) avoids the first exclusion and lies inside the second. Both saved entries can generate the same grid. The current feasibility test must distinguish them. Coordinates in this example are given before ranking, with the two lines placed in the same endpoint gap on each axis.
\subsection{What the scan guarantees}
At most \(L=1+\lceil\log n\rceil\) depths occur in the computation of \(F\), since each recursive side has at most half the objects. Every packing partitions over the nodes. Conversely the optimal interval solutions at a fixed depth combine into a packing since their subproblems are horizontally separated. Thus
\begin{equation}\label{proxy}
                        \OPT(A)\le F(A)\le L\OPT(A).
\end{equation}
The scan controls objects completely between two lines. Rectangles which extend across one of the lines may have much larger total weight.
\begin{lemma}[Strips]\label{strips}
Given \(A\) and \(\theta>0\), one can choose \(O(1+L\OPT(A)/\theta)\) lines per axis in polynomial time so that each strip between consecutive lines has contained optimum at most \(\theta\). Here only members of \(A\) wholly contained in the strip count. If the grid must be a subgrid of a given grid with bound \(\theta'\) on \(A\), one obtains bound \(\max\{\theta,\theta'\}\) with the same order of line count. Prescribed bundles from the given grid can then be added.
\end{lemma}
\begin{proof}
For the vertical strips scan the remaining candidates in order of increasing right endpoint until the first prefix \(P\) with \(F(P)>\theta\), testing every prefix. Use the bundle immediately before this last endpoint. All candidates wholly in the finished strip lie in the preceding prefix. Remove all candidates starting to the left of the bundle, including the whole of \(P\). The right endpoint that triggered the cut precedes every remaining left endpoint. Thus successive triggering prefixes have horizontally disjoint spans, and each has optimum greater than \(\theta/L\). If no prefix triggers, finish. Apply the same rule with the axes exchanged.

For each requested bundle keep the closest available bundles on either side in the given grid, keeping the bundle itself if available and using the frame at the extremes. A new strip is either contained in one requested strip or is itself one strip of the given grid. Further refinement can only decrease the contained optimum.
\end{proof}
\paragraph{How the bounds persist.}
In the proof we shall use transitions in which the child floors are interior-disjoint subsets of the old floor. Refinement can only shrink a floor. Coarsening retains its mask and core supports and leaves the floor unchanged. For example, when a selected rectangle is excluded in two children, its core is added to both masks but neither floor contains any of its interior. In such comparison trees \(A(X')\subseteq A(X)\) for a child \(X'\) of \(X\). On the full grid the contained optimum of every strip is zero. Lemma~\ref{strips} therefore gives the maximum of the currently open thresholds as a valid strip bound. After a return the caller's old bound applies again, by containment. At each fixed entry position the enlarged candidate optima add to at most \(\OPT\), since their packings lie strictly inside regions with disjoint interiors. We use this argument separately for each comparison tree.

For the full hierarchy put \(h=1+\lceil\log(pdL)\rceil\). From~\eqref{proxy}, \(\OPT(A)/\theta_i(A)\le R_i\) for nonempty \(A\). Thus the number of grid lines per axis is at most
\begin{equation}\label{sizei}
           m_i=O(1+k_i+b+L R_i),\qquad \log m_i=O(d_i+h).
\end{equation}
For the shorter hierarchy the same calculation with \(2^{C_1d_i}\) or \(2^{C_4d_i}\) in place of \(R_i\) gives \(m_i=2^{O(d_i)}\) even after including the reference lines. The ancestor closure costs at most a factor \(O(1+\log n)\) in the number of lines. Indeed \(d_i\ge D_*\), \(d\ge q^{10}\) and \(\log L+\log k=O(D_*)\). The use of these last inequalities when a bound on solution size is supplied is explained in Section~\ref{stack}.

\section{One subdivision of a weighted packing}\label{ordinary}
Suppose we are given a packing \(S\) of weight \(W\) in the current open set. We use it only to show that at least one of the enumerated transitions is good. We first partition the mask into a linear number of simple cells, assigning every large object a separate core cell. The next task is to separate the cells cheaply without recording a long list of large objects. We finish by proving a bound that can be summed over a tree.

\subsection{An aligned partition of small load}\label{sec:cut}
Fix a witness packing \(S\) in the open set, of weight \(W>0\). Let \(s\ge 2\) and \(\lambda=W/s\). Assume that each grid strip has contained weight at most \(\lambda\) for \(S\). Call members of weight greater than \(\lambda\) heavy and the others light. The heavy members and the exclusions are called \emph{designated rectangles}. They are pairwise disjoint and every one has a positive-area core. The assertion for a heavy member follows from the strip bound and the use of bundles. A cell meets an object if their interiors intersect.

A cell will have load equal to the weight of the light members it meets. A bound on the load of every cell is needed since we do not know which cells a planar separator will use.
\begin{lemma}\label{partition}
There is a partition of \(D\) into \(O(a(D)+|\Holes|+s)\) interior-disjoint closed grid rectangles such that every designated core is one cell and each cell meets light members of weight \(O(\lambda)\).
\end{lemma}

\begin{proof}
We first construct a partition without the grid restriction. Remove the interiors of the prescribed cores, treating each as one cell and working in the remaining two-dimensional parts. Enlarge each light rectangle slightly, preserving strict containment and disjointness from every other enlarged rectangle and all designated rectangles. Choose the new coordinates distinct and off the grid. Sample these enlarged rectangles independently with probabilities
\[
 q_R=\min\{1,w(R)/\lambda\}.
\]
Each sampled rectangle becomes one cell. In the remaining open area extend vertical walls from corners to the first horizontal obstruction wherever the vertical direction enters the open area. Equivalently, continue every vertical side maximally into free space at its two ends. Use the fixed boundary in the same way, with coincident wall intervals taken in union. At a diagonal contact use the separate open sectors. This vertical decomposition has rectangular faces, since no reflex corner remains in an open face. It has linear size in the number of fixed corners and sampled rectangles. Each corner produces only constantly many wall ends, and parallel extensions do not cross.

\paragraph{Removing a logarithmic sampling loss.}
For a free face \(Q\) write \(u(Q)\) for the total weight of all enlarged light rectangles meeting its open interior divided by \(\lambda\). We claim that
\begin{equation}\label{sample}
 {\mathbb E}\sum_{Q\ {\rm free}}(1+u(Q))^2
       =O(a(D)+|\Holes|+s).
\end{equation}
For each possible face, its top and bottom supports and a source of each vertical side use at most four sampled rectangles. Fixed parts of the boundary are always present. If these supports and sources survive thinning of a sample giving \(Q\), then \(Q\) remains a face. Indeed the horizontal supports still bound its whole width. The vertical walls still extend across its height, since the free portions of their paths have only increased. No new wall in its interior can enter through a horizontal support. A source there would have already been present. The general position of sampled sides rules out a new source in the relative interior of a horizontal support. Fixed coincidences do not change under thinning. In particular a horizontal support may consist of several collinear fixed portions. If it involves a sampled horizontal side, that side alone supports the width, since no other horizontal side has its ordinate and an endpoint in the open span would give a vertical wall. At each vertical supporting coordinate at most one sampled rectangle can be a source, even if several fixed walls coincide there.

Independently retain each sampled rectangle with probability \(1/2\). Write \(\Pr_1(Q)\) and \(\Pr_{1/2}(Q)\) for the probabilities of a free face in the original and thinned sample. Conditional on the thinned sample giving \(Q\), each enlarged rectangle meeting it is absent from that sample and independently present in the full sample with probability \(q_R/(2-q_R)\). A rectangle with \(q_R=1\) makes \(\Pr_1(Q)=0\). Otherwise
\[
  2^{-4}\Pr_1(Q)
  \ \le\ \Pr_{1/2}(Q)\prod_{R\ {\rm meeting}\ Q}
             \left(1-\frac{q_R}{2-q_R}\right)
  \ \le\ \Pr_{1/2}(Q)e^{-u(Q)/2}.
\]
The left inequality counts samples in which the face survives. The choices of defining rectangles can be made after seeing the full sample. Summing and using the boundedness of \((1+u)^2e^{-u/2}\) and the expected linear size at half sampling proves~\eqref{sample}.

Fix a sample attaining the bound. Inside each free face put \(O(1+u(Q))\) lines on each axis so that the endpoints of meeting rectangles strictly inside any one resulting projection interval have total weight at most \(\lambda\). Use consecutive groups of endpoint weights, closing a group before its weight would exceed \(\lambda\). Two consecutive full groups together weigh more than \(\lambda\). Each member has weight at most \(\lambda\). Place lines in gaps. A rectangle meeting a resulting cell either contributes one of these endpoints on some axis or covers its open interior. At most one rectangle can cover the cell. Hence each cell meets weight at most \(3\lambda\). The number of cells is bounded by~\eqref{sample}. The sampled and core cells already have the required load. We now use the original light rectangles.

\paragraph{Aligning the cells.}
Split each rectangle of the partition at the first and last grid lines it contains on both axes, omitting empty pieces. Keep all resulting grid rectangles, in particular the cores. Every other piece lies in a single column or a single row of elementary cells. Mark every still uncovered elementary cell whose closure contains a corner of a piece, and make each marked cell a separate rectangle. There are linearly many such cells. In any one of them the light rectangles contained in its column or in its row have total weight at most \(2\lambda\). Each remaining light rectangle meeting it contains a grid vertex of the cell, since it reaches a side in each projection. This contributes at most \(4\lambda\) more.

Inside any unmarked uncovered elementary cell, the pieces meeting its interior all traverse the cell vertically or all traverse it horizontally. In fact each piece is thin in at least one direction, and a piece failing to traverse in the other direction would have a corner in the closure. Two transverse traversals would overlap. In a column take maximal consecutive runs of the vertical type, and do the symmetric operation in a row for the horizontal type. The subdivision across a vertical run stays fixed throughout the run. A change requires a piece corner on a traversed cell. At a run end a traversing piece must end or the next cell is marked or outside the frame. An ending piece has a corner in the column there. Thus the number of runs is linear in the original number of pieces, counting also the ends at the frame by the incident piece corners. A light rectangle meeting a vertical run and not contained in its column meets one of the two outermost traversing pieces. They have load at most \(3\lambda\) each. Including the column load gives at most \(7\lambda\). The same bound holds in the other orientation. This finishes the aligned partition.
\end{proof}

\subsection{Contacts between a cell and the excluded rectangles}
The following observation is used to keep the number of guessed objects small. Measure distances first in units of grid rows and columns. A designated rectangle extends beyond its core by less than one unit on each side.

\begin{lemma}\label{contacts}
The partition of Lemma~\ref{partition} can be refined within the same size bound, keeping all cores intact, so that a noncore cell can meet designated rectangles in just the following ways.
\begin{enumerate}
\item It can occupy the elementary position diagonally beyond a core corner. For each core there are at most four such incidences.
\item It can lie along a side of a core in the immediately adjacent row or column, with its entire common span covered by that side. At most two such cores occur for one cell, and if there are two they are on opposite sides.
\end{enumerate}
The simple graph joining pairs in the second case is planar, even when the same pair occurs at many cells.
\end{lemma}
\begin{proof}
For each noncore rectangle separate its first and last elementary rows and columns, using a single strip when they coincide. Subdivide the perimeter strips at endpoints of common sides with cores. Isolate the elementary cells diagonally beyond core corners whenever they belong to the noncore area. These are perimeter positions, since an interior elementary cell has all its neighbors within the same noncore rectangle. The strips have thickness one, so the extra cuts have linear total size. Indeed the original positive-length side adjacencies form a simple planar graph, and each diagonal position costs constantly many cuts. A diagonal position already inside a different core cannot meet the designated rectangle because the actual rectangles are disjoint.

For full side contacts in perpendicular directions the two actual rectangles would share the intervening grid vertex, which lies in both of their interiors. Contacts on the same side are unique by disjointness. For each opposite pair use one two-edge path through a common noncore cell in the planar side-adjacency graph. No such intermediate cell serves another pair. Suppressing the intermediate vertices yields a planar graph.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.86cm,y=.68cm,every node/.style={font=\small}]
\fill[teal!11] (0,0) rectangle (4,5);
\fill[teal!11] (5,0) rectangle (9,5);
\fill[orange!24] (4,0) rectangle (5,2);
\fill[orange!24] (4,3) rectangle (5,5);
\draw[gray!45] (0,0) grid (4,5);
\draw[gray!45] (5,0) grid (9,5);
\draw[gray!45] (4,0) grid (5,2);
\draw[gray!45] (4,3) grid (5,5);
\draw[teal!70!black,thick] (0,0) rectangle (4,5);
\draw[teal!70!black,thick] (5,0) rectangle (9,5);
\draw[blue!60!black,thick,dashed] (-.25,-.28) rectangle (4.28,5.25);
\draw[blue!60!black,thick,dashed] (4.72,-.3) rectangle (9.3,5.22);
\node[fill=teal!11] at (2,2.5) {\(\core_G(J)\)};
\node[fill=teal!11] at (7,2.5) {\(\core_G(J')\)};
\node at (4.5,4) {\(C_1\)};
\node at (4.5,1) {\(C_2\)};
\end{tikzpicture}
\caption{The two cores have two common cells. The white square between \(C_1\) and \(C_2\) is outside the mask. Dashed sides show the actual excluded rectangles. If \(C_1\) carries the smaller of the two costs, either \(C_1\) connects the surviving cores or its removal charges a core. The same choice resolves the assignment of \(C_2\).}
\label{fig:contacts}
\end{figure}

\subsection{The planar separator used below}\label{sepabstract}
Figure~\ref{fig:contacts} explains why several contacts can be paid for at a single cell. To turn this into a bound we give the vertices of a graph two different numbers. Its \emph{cost} is what we pay when removing a vertex. Its \emph{mass} is what we want to balance. We use the planar separator with vertex costs of Aleksandrov et al.~\cite{ADGM}, also stated as Theorem 6.1 in the manuscript of Maheshwari and Zeh~\cite{MZ}. We give the argument for the order of magnitude needed here.

\begin{lemma}\label{planar}
Let \(G\) be a finite planar graph with nonnegative costs \(c_v\) and nonnegative masses of sum \(W\). For \(0<t<1\) there is a set of vertices of cost \(O(\sqrt{\sum_v c_v^2/t})\) whose removal leaves every component of mass at most \(tW\). The implicit constant is absolute.
\end{lemma}
\begin{proof}
Delete loops and parallel copies. If \(W=0\) remove nothing, and if all costs are zero remove all vertices. Otherwise write \(C=\sum_v c_v^2\) and \(h=\sqrt{tC}\). Connect the components in a plane drawing if necessary. Choose a root and give each vertex the shortest distance from it with the costs of all vertices on a path, including the endpoints, charged. Choose a shortest path tree, breaking zero-cost ties by the number of edges. For a vertex \(v\) at distance \(d(v)\), mark the interval \([d(v)-c_v,d(v)]\). Choose a uniform real offset in \([0,h)\) and remove each vertex whose interval contains the offset plus an integer multiple of \(h\). Its probability of removal is at most \(c_v/h\). The expected cost is at most \(C/h\). Fix an offset achieving this bound and avoiding all interval endpoints.

Adjacent retained vertices have overlapping distance intervals, since \(d(v)\le d(u)+c_v\) and conversely. They lie in one open gap between successive marks of the arithmetic progression. For each such gap \((a,a+h)\), keep all the vertices with intervals inside it. Add a root of cost and mass zero so that each vertex has a tree path from that root of cost at most \(h\). Here is a planar way to do this. If \(a>0\), contract the connected set of vertices at distance less than \(a\), together with the vertices whose intervals cover \(a\). This set is connected by the shortest path tree. Each retained tree path, followed backwards, reaches this contracted set after cost at most \(h\). Delete all other vertices outside the gap. If the gap contains zero, use the original tree paths with a zero-cost vertex attached above the original root. Empty gaps need no treatment.

In each resulting plane graph triangulate by adding edges, keeping a rooted tree of path cost at most \(h\). One may first add zero-mass, zero-cost vertices in small graphs and attach them to the tree. The dual edges corresponding to edges outside the tree form a tree on the faces. Indeed removing the primal tree from the sphere leaves a connected complement, and Euler's formula gives exactly one fewer such dual edges than faces. Assign each original vertex mass to one incident face. Root the dual tree. In order from leaves to root collect the still unassigned mass of a subtree, and whenever it exceeds \(tW\) select its top face and pass zero upwards. Across all gaps at most \(1/t\) faces are selected, since each such decision accounts for disjoint mass exceeding \(tW\). Every component of the dual trees left after deleting the selected faces has mass at most \(tW\).

Remove the primal tree paths to the three corners of every selected face. This costs at most \(3h/t\). To see why the mass condition holds, consider a surviving vertex \(x\). No descendant of \(x\), including \(x\), is on a selected face. All faces around \(x\) belong to the same remaining dual component. Across a nontree edge this is immediate. For a tree edge incident to \(x\), the subtree below that edge contains no corner of a selected face. Follow the cut around this subtree. Its dual edges form a cycle, since the subtree and its complement are both tree-connected. Equivalently, the dual cut edges have even degrees and just one is outside the dual tree, namely the dual of the given tree edge. The rest of the cycle provides a detour in the dual tree using only faces incident with the subtree. Thus consecutive faces at \(x\) are connected even across this edge. Adjacent surviving vertices share an incident face. Their entire component consequently contributes to one remaining dual component. Discarding the auxiliary vertices cannot increase its mass. The cost bound follows from \(C/h+3h/t=4\sqrt{C/t}\).
\end{proof}

\subsection{A bound for weights at many separators}
A rectangle may be among the heaviest members over many consecutive steps. The following choice of separator masses lets us keep only \(O(p)\) exact indices in any one descriptor. This removes a factor of order \(1+\log B\) from the exact lists in the polynomial-exponent scheme.

For a positive integer \(a\), let \(w_a(S)\) be the \(a\)th largest weight in \(S\), interpreted as zero if \(|S|<a\). Put
\[
  N_a(S)=\left(\sum_{R\in S}\min\{w(R),w_a(S)\}^2\right)^{1/2}.
\]
If this is positive, give each \(R\) normalized mass
\(\nu_a(R,S)=\min\{w(R),w_a(S)\}^2/N_a(S)^2\). Otherwise use zero mass. For \(S'\subseteq S\) the cap can only decrease. Consequently
\begin{equation}\label{capmon}
  N_a(S')^2\le N_a(S)^2\sum_{R\in S'}\nu_a(R,S),
  \qquad \sqrt a\,w_a(S)\le N_a(S).
\end{equation}

\begin{lemma}[Capped weights]\label{capped}
Let a rooted forest carry subsets \(S_v\) of one weighted family of total weight \(W_0\). Roots have disjoint sets, and children have disjoint subsets of their parent's set. Count any collection of nodes \(v\) at which every child has at most \(1/4\) of the normalized \(\nu_a(\cdot,S_v)\) mass. Then
\[
                   \sum_{v\ {\rm counted}} N_a(S_v)\le
                               \frac{4W_0}{\sqrt a}.
\]
There is no requirement on steps between counted nodes.
\end{lemma}
\begin{proof}
Charge the norm at a counted node proportionally to its normalized mass. Fix an object of weight \(w\). It follows at most one path. Along this path the positive norms \(N\) at counted nodes decrease by a factor at least two by~\eqref{capmon}. Its charge at any one of them is at most
\[
                 \min\left\{\frac{w^2}{N},\frac{N}{a}\right\}.
\]
Use the first bound while \(N\ge \sqrt a\,w\) and the second afterwards. Each geometric sum is at most \(2w/\sqrt a\). The assertion follows by addition.
\end{proof}

\paragraph{Example of the charge.}
Take \(a=4\) and a rectangle of weight \(3\). Write \(N\) for the current capped norm. Its charge is at most \(\min\{9/N,N/4\}\). For successive norms \(24,12,6,3,3/2\) these bounds are \(3/8,3/4,3/2,3/4,3/8\). The change occurs at \(N=\sqrt a\,w=6\). The charge increases geometrically up to that point and then decreases geometrically. The proof uses the same calculation even if some intermediate norms are skipped.

\subsection{An ordinary transition}
We next combine the two estimates. The parameter \(k\) pays for boundary turns. The parameter \(b\) pays for the actual identities of exclusions. They may be quite different. We first choose a small constant \(\gamma\) for the desired reduction of the budgets. All constants in the following lemma are uniform in \(k,b,S\).
\begin{lemma}[One step]\label{onestep}
Fix a sufficiently small constant \(\gamma>0\). There are constants \(c_*,c^*,C>0\) depending only on \(\gamma\) with the following property. Let \(k,b\) be sufficiently large integers with \(b\le c_*k\), \(a(D)\le2k\) and \(|\Holes|\le b\). Put \(s=\lfloor c^*k^2\rfloor\ge2\) with \(c^*\le1\). Assume the strip bound \(W/s\) of Section~\ref{sec:cut}. For a sufficiently small fixed \(\delta>0\) put \(q=\lfloor\delta b\rfloor\) and \(a=q^2\). This notation for \(q\) is local to the present lemma and its proof. There exists a feasible transition with at most \(C\) children, each of complexity at most \(\gamma k\), with at most \(\gamma b\) exclusions and assigned witness weight at most \(W/2\). Each child also receives at most a quarter of the normalized \(\nu_a\) mass of \(S\). The transition may select at most \(\gamma b\) members directly. The total lost weight is at most
\begin{equation}\label{loss}
                  C\left(\frac{W}{k}+N_a(S)\right).
\end{equation}
\end{lemma}

\begin{proof}
Use the refined partition and its planar side-adjacency graph. At each grid vertex that is a core corner add one auxiliary vertex joined to all distinct incident cells. This is planar. Place each cell vertex in its interior and connect it inside the cell to the relevant grid points and to an interior point of each shared side. These spokes can be drawn without crossings. In particular a diagonal incidence has a path of length two through the corner. Let \(N\) denote the number of vertices, so \(N=O(k+s)\).

\paragraph{Costs.}
Protect a heavy member if it is among the first \(a\) members of \(S\) in decreasing weight order, breaking ties by index. For each designated rectangle \(J\) put
\[
 c_J=\begin{cases}
 1/q & \text{if \(J\) is protected or an old exclusion},\\
 w(J)/N_a(S) & \text{otherwise}.
 \end{cases}
\]
The second case requires \(|S|>a\). Every such weight is at most \(w_a(S)\), hence
\[
 \sum_J c_J^2\le b/q^2+1+
 \frac{1}{N_a(S)^2}\sum_{\text{unprotected heavy }J}w(J)^2\le 3
\]
for sufficiently large \(b\), interpreting an empty term as zero. Charge a base cost \(1/\sqrt N\) to each graph vertex. Add the following costs, keeping the labels \(J\) of their contributors.
\begin{enumerate}
\item Add \(c_J\) at the core of \(J\), at each of its corner vertices and at each noncore cell diagonally beyond such a corner.
\item For each distinct opposite pair from Lemma~\ref{contacts}, choose \emph{one} common cell. At this cell add \(\min(c_J,c_{J'})\), labelled by a minimizing rectangle.
\end{enumerate}
The sum of squared vertex costs is bounded by an absolute constant. Indeed at any vertex there are constantly many contributions. Each designated rectangle has at most nine contributions in the first rule. For the second, orient the simple planar graph of pairs with outdegree at most five by repeatedly removing a vertex of degree at most five. Charge each squared minimum to the tail's squared cost, at most five times per tail.

\paragraph{Masses and groups.}
Assign \(w(R)/W\) to one cell meeting each light \(R\) and \(w(J)/W\) to the core of each heavy \(J\). For each object credit its normalized \(\nu_a\) mass to the same cell. Give mass \(1/b\) to every old exclusion core. At every boundary vertex of \(D\) distribute its number of turns divided by \(2k\) equally among its occupied quadrants, crediting the cells there. Total mass is at most four. Choose a small \(\eta>0\). Apply the cost separator with \(t=\eta/4\). Every remaining component has mass at most \(\eta\). Combine components greedily into groups of mass at most \(2\eta\), closing a group before its mass would exceed this bound. This gives \(O_\eta(1)\) groups. The removed vertices have total cost at most an absolute function \(C_\eta\) of \(\eta\), so they include at most \(C_\eta\sqrt N\) cells.

Call a designated rectangle charged if a removed vertex bears its label. There are at most \(C_\eta q\) charged old exclusions and protected members together. Select all charged protected members directly. Discard charged unprotected heavy members of total weight at most \(C_\eta N_a(S)\). Discard all light members meeting removed cells. By Lemma~\ref{partition} these cost \(O_\eta(\sqrt N W/s)\).

\paragraph{Assigning the removed cells.}
Each uncharged designated rectangle has a surviving core. Every surviving cell meeting it is in the core's group, by a shared side or the surviving corner vertex. If a removed noncore cell meets an uncharged rectangle, assign it to the latter's group. This rule is consistent. A diagonal contact at a removed cell would have charged the rectangle. Two uncharged side contacts must form an opposite pair. Their chosen common cell survived, since otherwise one of the two would be charged. Thus both cores belong to the same group. This reasoning also covers arbitrarily many disconnected contacts between the same pair. Leave other removed cells unused.

Every remaining light member has all its cells in one group. Indeed the cells intersecting its interior are connected by side adjacency, as seen by paths avoiding the finitely many partition vertices. Every uncharged heavy member is also covered by one group. No input side lies on a grid line, so the closed rectangles retained in a group lie strictly inside its mask. Their assigned total weight is at most \(2\eta W\) by the mass bound.

Give each group the uncharged old exclusions whose cores lie in it. Give every group all charged old exclusions and all directly selected rectangles as exclusions, adding their cores to its mask if necessary. These additions are whole partition cells. They create overlaps only in excluded areas. An uncharged old exclusion meets no cell assigned to a different group, and cannot touch it on the boundary alone since its endpoint coordinates are off the grid. The new open sets therefore satisfy all transition conditions. Each list has size at most \(2\eta b+C_\eta q\).

\paragraph{Counting turns.}
Before adding the extra cores, every turn of a group is at an old turn or a corner of a removed cell. To see this, away from such positions the old boundary is absent or straight and each removed cell present locally occupies a half-plane or the whole neighborhood. The remaining occupied sectors, if any, are connected by sides, unless they are separated by a removed corner. Reassigning whole removed cells therefore creates no turn there. At an old turn where the group has a surviving quadrant it received mass at least \(1/(6k)\). If it has only reassigned quadrants there and makes a turn, at least one reassigned rectangle has a corner there. Allowing two turns per position, the number of turns is at most
\[
              24\eta k+8 C_\eta\sqrt N+8 C_\eta q.
\]
The last term covers the extra cores, which are whole cells with disjoint interiors from the other cells. Adding a cell may also restore a turn at a vertex along its side that was straight before. At such a point a previously straight half-plane can only remain straight or become full. Thus any new position of a turn is a corner of the added cell. At an existing turn the count cannot increase when filling a straight half-plane there.

Choose \(\eta\) sufficiently small in terms of \(\gamma\), then \(\delta\) small in terms of \(\gamma,C_\eta\), then \(c^*>0\) sufficiently small, using \(N=O(k+c^*k^2)\), and \(c_*\le1\) sufficiently small. For large \(b,k\) these choices ensure all stated budgets, including \(2\eta\le1/4\). Now \(\sqrt N/s=O_\gamma(1/k)\). Every surviving member is assigned to the group that received its two masses. In particular, the normalized mass of the members passed to a child is at most \(2\eta\), even if some of the removed cells were added to its mask. No surviving light member meets a removed cell and no uncharged heavy member loses its core. This proves~\eqref{loss}.
\end{proof}

\section{Proof for the full hierarchy}\label{sec:first}
Choose \(\gamma\le 1/(2C_0)\), with \(C_0\ge1\) from Lemma~\ref{transfer}. Fix the constants of Lemma~\ref{onestep}, including an integer \(r\) bounding its arity. Choose \(B_0\) large enough for \(b\) and then \(A_0\) large enough for \(b\le c_*P\) and \(b\le P\). We may increase the two constants further for the error estimates.

\begin{proof}[Proof of Theorem~\ref{main}]
We exhibit choices, starting with the surviving members of a fixed optimum. At a push the members of the comparison packing belong to the family used in the scan. Use the transition of Lemma~\ref{onestep} whenever the stopping test below permits it. The closed cores reinserted into several masks are exclusions in all of them. Hence sibling floors have disjoint interiors and are contained in the old floor. This establishes the nesting required in Section~\ref{basic} by induction.

After a transition the child has at most \(\gamma k_i\) turns and \(\gamma b\) exclusions. A return has at most \(C_0\gamma(k_i+b)\le k_i\) turns. Thus the second call fits after the first. Just before the local instruction of a level-\(i\) call we have at most \(k_{i+1}\le2k_i\) turns if there were subcalls, and at most \(k_i\) otherwise. This checks the input hypotheses of the ordinary transition except for the strip bound.

Track an optimum after the preliminary discard. An empty assigned packing can always terminate. At a step of positive assigned weight \(W\), stop with the empty answer if
\[
                W<K^2\max_{j\ {\rm open}}\theta_j(A_j).
\]
Otherwise every strip has contained witness weight at most \(W/K^2\le W/s\) for the current \(s=\lfloor c^*k_i^2\rfloor\). Use the transition of Lemma~\ref{onestep}. Witness families are disjoint among children, and each child's weight is at most half the parent's. These are comparison choices only. The algorithm need not identify them. After the full word no nonempty witness remains since \(2d-1>\log(nM/\mu)\).

\paragraph{Early stops.}
Charge each stop to a maximizing open phase. For one phase entry with floor family \(A\) the total number of descendant steps within that phase, across all its branches, is at most \(r^{2d_i+1}\). The charge is at most
\[
 r^{2d_i+1}K^2 F(A)/R_i \le \OPT(A)/(16pd).
\]
At one position of the word the entry floors have disjoint interiors. The corresponding \(\OPT(A)\) therefore sum to at most \(\OPT\). There are \(\sum_{i=0}^T2^i=2d-1\) positions. Thus all early stops together cost at most \(\OPT/(8p)\).

\paragraph{Separator losses.}
At any step position the total \(W\) over its nodes is at most \(\OPT\). Thus the first term of~\eqref{loss} sums to at most
\[
        C\OPT\sum_{i=0}^T \frac{2^i}{k_i}
       \le \frac{C\OPT}{P}
       \left(1+\sum_{j=0}^T2^{-j/2}\right).
\]
Indeed \(2^i/k_i\le P^{-1}((T+1)^{-1}+d_i^{-1/2})\) and \(d_i=2^{T-i}\). For the second part use Lemma~\ref{capped} with the same rank \(a=\lfloor\delta b\rfloor^2\) at every position. It costs \(O(\OPT/b)\) over the whole tree. We may choose \(B_0\) and \(A_0\) so that each part costs at most \(\OPT/(4p)\). With the initial discard and early stops the total is at most
\[
          \left(\tfrac18+\tfrac18+\tfrac14+\tfrac14\right)\OPT/p
                    \le \OPT/p .
\]
An empty continuation is legal. Every member left after a complete word would have weight below \(\mu\), which is impossible. The other members have been selected or charged. Taking maxima can only increase the value. Lemma~\ref{sound} completes the approximation proof.

\paragraph{Time.}
At level \(i>0\) a saved descriptor uses coordinates on its caller's grid. The mask and its core list use \(O((k_i+b)(d_{i-1}+h))=O(k_i(d_i+h))\) bits, since \(d_{i-1}=2d_i\). The root entry is fixed. The current mask and a constant number of trial masks use the same order of bits. Only the current exclusions, the direct list and the trial lists use exact input indices. Together they cost \(O(b\log n)\). Hence, up to a polynomial bit factor, the logarithm of the number of entries times the maximum number of trials per entry is
\begin{align}
 O\left(\sum_{i=0}^T k_i(d_i+h)+b\log n\right)
 & = O\big(Pd((T+1)^2+h)+b\log n\big)\label{fullcount}\\
 & = O\big(p((1+\log\log n)^2+\log p)\log n\big).\nonumber
\end{align}
For the first line use \(k_i d_i\le 2Pd(T+1)\) and \(\sum_i k_i\le 2Pd\sum_{j=0}^T2^{-j/2}\). For the second use \(d=O(\log n)\), \(T=\log d\) and \(h=O(1+\log p+\log\log n)\). Since \((1+x)^2\le2(1+x^2)\), this is the exponent in Theorem~\ref{main} after division by \(\log n\).

The word has fewer than \(6d\) instructions. At most \(O(n)\) lines of either orientation actually occur on any grid. Clip any vacuous budget to the number of possible grid turns or input indices when enumerating lists. A common denominator for the input weights has bit length at most a constant times \(|I|\), and a sum of selected weights adds at most \(O(\log n)\) bits beyond the largest scaled weight. Strip estimates and their threshold factors also have polynomial bit length. Store the table in a dictionary indexed by the descriptions, with polynomial bit overhead per lookup. During reconstruction omit zero-valued branches. A positive branch contains an output rectangle, so the number of visited occurrences is bounded by the maximum depth times \(n\), up to a constant factor. The same argument applies when local counters are used, with the longer depth included in the running time. This proves the claimed bit bound.
\end{proof}

\section{Stopping the hierarchy early}\label{poly}

\paragraph{The distinction between two trees.}
The reference tree specifies a packing and the regions that should contain its remaining rectangles at the end of a phase. The search tree specifies transitions fitting the table. The trees may have different branches. Their agreement concerns the assignment of the rectangles still under consideration. In particular a single reference exit may receive several disjoint portions of the actual packing.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.74cm,y=.64cm,font=\small]
\foreach \x/\name in {0/Reference order,9/Search order}{
\begin{scope}[shift={(\x,0)}]
\fill[teal!12] (0,0) rectangle (3,4);
\fill[blue!9] (3,0) rectangle (6,4);
\draw (0,0) rectangle (6,4);
\foreach \u/\v/\s in {.4/.5/A,3.55/.5/B,.4/2.5/C,3.55/2.5/D}{
\draw[fill=white] (\u,\v) rectangle ++(2,1);
\node at (\u+1,\v+.5) {\(\s\)};}
\node at (3,4.55) {\name};
\end{scope}}
\draw[very thick,teal!80!black] (3,0)--(3,4);
\draw[very thick,teal!80!black] (9,2)--(15,2);
\draw[thick,dashed] (12,0)--(12,4);
\draw[->] (6.4,2)--(8.6,2);
\end{tikzpicture}
\caption{A simple example of the required correspondence. The reference exits are the two colored columns. A horizontal cut can be made first in the search. Clipping both rows along the dashed line gives two pieces for each reference exit. Lemma~\ref{clip} handles the general case.}
\end{figure}
If \(d<q^{10}\), then \(\log d=O(1+\log B)\). Since \(p\le B\), inequality~\eqref{fullcount} proves Theorem~\ref{polytheorem} in this case. In the rest of the proof \(d\ge q^{10}\). Use \(k_i=2^iP\), \(k=k_T=qP\), and \(D_*=d/q\) as in~\eqref{shortk}.
\paragraph{Why two decompositions are used.}
A short hierarchy has only \(O(\log B)\) open phases. At its deepest level a phase may still need a number of successive halvings of order \(\log n/B^{O(1)}\). If we halve the weight repeatedly with the same boundary budget, the first term of~\eqref{loss} accumulates too often.
We first construct a comparison tree in which intermediate boundaries during these halvings are allowed to be very large. Only its entry, its exits and the grids they determine will be used. Call it the \emph{reference tree}. We can now extend segments using all relevant grids before invoking the segment lemma once. A second tree, called the \emph{search tree}, assembles the reference exits in a different order. Its intermediate boundaries must fit the table. The search tree can subdivide a reference exit among many states.

\subsection{Grids and the part outside the cores}
For a mask and its exclusions let the \emph{floor} be the closed union of cells of \(D\) outside the interiors of the excluded cores. A candidate is strictly inside the floor. The floor has \(O(a(D)+|\Holes|)\) turns, since the cores are disjoint whole rectangles in \(D\). At coarsening keep the extreme lines of every core. At refinement use Lemma~\ref{transfer}. The floor is unchanged in the first case and can only shrink in the second. In the proof of Lemma~\ref{onestep}, the floors of the children are interior-disjoint subsets of the old floor. This follows from assigning whole cells and including any repeated core as an exclusion. The core of a directly selected member can be set aside as a separate rectangle in the old floor.

On each axis put the bundles of the full grid in a balanced binary search tree in their geometric order. Require reference grids to contain the ancestors of every included bundle. This costs a factor \(O(1+\log n)\) in the number of lines. The highest bundle in a nonempty interval of bundles is unique. If an input projection contains a line of an ancestor-closed grid, the highest bundle in that projection is included. Indeed, the least common ancestor of two bundles lies between them in the search order, so the topmost bundle of the projection is an ancestor of every bundle it contains. Fix one line of this highest bundle for each projection of each object. This defines two coordinates \(x_R,y_R\) once for all grids.

\subsection{The reference tree}\label{reference}
Construct a reference tree using the same two successive calls at each nonfinal level. Let us describe what takes the place of one ordinary transition at the deepest level. We use \(D_*\) consecutive ordinary transitions on the same grid, with budgets, in order,
\[
       (2^j k, b), \qquad j=D_*-1,D_*-2,\ldots,0.
\]
Use Lemma~\ref{onestep} with \(\gamma\) sufficiently small to fit each next step, including the final return. At earlier levels use the ordinary step after the two calls. There are fewer than \(2d\) steps on a path, at least \(d\) in the full word. Choose the grid by Lemma~\ref{strips}, keeping the supporting and extreme bundles as above, with threshold
\begin{equation}\label{newtheta}
   \theta_i(A)= F(A)\,2^{-C_1 d_i},
\end{equation}
where \(A\) is the family strictly inside the reference floor. Its entry data are small enough to be tried at a push. There is no need to store the intermediate masks in the \(D_*\) steps. To see the path length, there are \(q\) last-level positions contributing \(qD_*=d\) steps and \(q-1\) earlier positions contributing one each. A full branch has \(d+q-1<2d\) steps, enough to finish the packing by halving.

\paragraph{A threshold estimate used several times.}\label{threshold}
Fix constants \(c,c'>0\) independent of the thresholds. For a family of entries at level \(i\) let \(F_v\) denote the estimate at entry \(v\). Suppose a charge to \(v\) is at most \(2^{c d_i} F_v 2^{-C d_i}\). By~\eqref{proxy} and disjointness at a fixed position, the total over all levels is bounded by
\begin{equation}\label{wholethreshold}
       L\OPT\sum_{i=0}^{T}2^i\,2^{-(C-c)d_i}
          \le 2qL\,2^{-(C-c)D_*}\OPT .
\end{equation}
This is at most \(\OPT/(c'p)\) for sufficiently large \(C\). Indeed \(\log(2c'pqL)=O(D_*)\). Factors polynomial in \(p,d,q,k,L\) can be included in \(2^{c d_i}\). The bound remains true for just the level-\(T\) entries and for a different comparison tree with the same disjointness at each position. The constants for counting descendants below do not depend on the exponents used in the strip thresholds.

\paragraph{Loss in the reference tree.}
At a step with turn budget \(k'\) stop if \(W<(k')^2\) times the largest open reference threshold. Otherwise the strip hypothesis holds. The budgets never exceed \(2^{D_*}k\), and the number of descendant steps within a level-\(i\) call is at most \(r^{2d_i+1}\). Charge a stop to the maximizing entry. Its total charge is at most \(r^{2d_i+1}(2^{D_*}k)^2F_v2^{-C_1d_i}\). Apply~\eqref{wholethreshold} with \(c'=100\).

The sum of the coefficients of \(W\) from Lemma~\ref{onestep}, apart from its fixed constant, is bounded over the positions by
\[
     \sum_{i<T}\frac{2^i}{2^iP}
       +q\sum_{j=0}^{D_*-1}\frac{1}{2^j k}
       \le \frac{T}{P}+\frac{2q}{k}
       =\frac{T+2}{P}.
\]
The norm term costs \(O(\OPT/b)\) by Lemma~\ref{capped}, with the same \(b\) throughout. We retain only the objects selected in the reference comparison. Further deletions from this packing will leave the reference grids and all its decisions fixed.
\paragraph{Data at the end of a last-level phase.}
In one such phase take the floors of its unfinished exits just before returning, and the cores of all objects chosen directly during its \(D_*\) steps. They form an interior-disjoint family of grid regions inside the entry floor. Apply the lemma even to a singleton that passes the stopping test. Such a singleton is heavy and has a core. Its weight is too large for assignment to a child, so it is selected directly. Ignore empty branches. Each exit descriptor fits the budget after return. Before return the total number of turns of this family, counting also the core corners, is at most
\begin{equation}\label{markbound}
                        k\, r^{O(D_*)}.
\end{equation}
Every retained object except a direct selection is strictly inside its assigned exit floor. The bound follows from the number of branches and the final budget. The terminal cores use four turns apiece regardless of the budget at which they were chosen. The unbounded intermediate masks are never enumerated.

\section{One family of segments for the entire tree}\label{segments}
Use the last-level reference grids only. At such an entry \(A\) write
\[
            u_A=F(A)2^{-C_2D_*},\qquad C_1\gg C_2 .
\]
Call an open strip rich if the total weight of the retained entry objects with an endpoint of their projection in the strip exceeds \(u_A\). Use the packing before any of the following removals. Each object in it is assigned to an entry exactly when it is still tracked there in the reference comparison. Delete every retained entry object wholly in a rich strip on either axis. There are at most \(4F(A)/u_A\) rich strips. For a strip we have a bound by the maximum of the open thresholds, which might be larger than \(\theta_T(A)\). To account for this, charge the loss to the maximizing open phase. It has at most \(r^{O(d_i)}\) descendant last-level entries, with at most \(4\cdot 2^{C_2D_*}\) strips per entry. By~\eqref{proxy},~\eqref{newtheta} and disjointness at fixed positions, the loss is at most \(\OPT/(100p)\) for sufficiently large \(C_1\).

\begin{lemma}[Simultaneous extensions]\label{extensions}
Each remaining rectangle admits three disjoint axis-parallel segments, one horizontal and two vertical, such that all segments for all objects are pairwise disjoint. The horizontal segment covers the whole width near \(y_R\). The two vertical ones cover the height near \(x_R\) except for a short open interval about the horizontal level. These short intervals are pairwise disjoint over the rectangles. In every last-level entry visited by \(R\), the horizontal segment extends across each rich vertical strip containing a horizontal projection endpoint of \(R\), except for small neighborhoods of the strip boundary lines. The analogous extension holds for the outer ends of the vertical segments.
\end{lemma}
\begin{proof}
Choose disjoint small neighborhoods of all full-grid lines on their axes, missing input endpoints. Use distinct levels sufficiently close to \(y_R\) in its neighborhood, and distinct abscissae for the two vertical parts sufficiently close to \(x_R\) in its neighborhood. The closures of the small gaps about the levels avoid each other. These choices are possible even if many levels use one neighborhood. First choose the finitely many distinct levels, then choose the gaps. All these coordinates are in the inner thirds of their neighborhoods. Each horizontal level and the abscissae of the two vertical parts avoid all grid lines. Each requested extension stops at the near edge of the far line's neighborhood. Take the longest requested extension on each end. The vertical pieces stop short of the horizontal level on opposite sides, so the three pieces of the same rectangle are disjoint.

Consider an extension of a horizontal piece in an entry with grid \(G\) across a rich strip \(I\). Its added portion lies in the entry floor's interior. Indeed the extending level avoids grid lines and it stays in the same column as the original endpoint until it stops. If it meets a vertical piece of another rectangle \(V\), that piece's abscissa cannot be close to a line of \(G\). Consequently the fixed highest bundle of \(V\) on this axis is absent from \(G\), so \(V\) is wholly in \(I\) in this projection. If \(V\) was still present in the entry this is excluded by deletion. If it had already been selected on the path to the entry, either its actual rectangle misses the mask or it is an exclusion with a core. To be precise, the geometric transition for a selected object forbids the object in all later open sets. In the reference construction of Lemma~\ref{onestep} it is passed on as an exclusion to every child. Whenever it ceases to be passed on, every cell assigned there misses it. Subsequent core additions are inside other disjoint exclusions. Thus the original vertical piece cannot meet the extension in this case.

Here is the precise invariant used in this argument. Immediately after selecting \(V\), every continuing child lists \(V\). On a given branch, as long as it remains listed, its current core is nonempty. The ancestor condition on the reference grid then places \(x_V\) on that grid. The abscissae of both vertical pieces are in the inner third of its neighborhood, whereas the added horizontal portion stays outside every such neighborhood of a current line. When \(V\) first disappears from the list, it is an uncharged old exclusion assigned to another group. Every cell of the new group misses \(V\), by the contact assignment and the fact that input endpoints are off the grid. The extra cores added to that mask are contained in rectangles disjoint from \(V\). From then on the floor on this branch, and hence every descendant floor, misses \(V\). This proves the assertion for the original part of a vertical piece. An extension made before selecting \(V\) requires a different argument.

For an intersection of two added portions, consider the two entries witnessing those portions. Incomparable entries have disjoint floor interiors. For comparable entries take the earlier one, breaking equality arbitrarily. The other object was still assigned there, so the rich-strip deletion at that entry rules out the intersection, exchanging axes if needed. An original piece belonging to an incomparable branch lies in that branch's floor before its own selection and hence outside the other floor. Original pieces from different objects are already disjoint. These arguments also apply when a single object visits many grids.

In particular this comparison uses the entries that generated the extensions, even when both rectangles have since been selected. At an intersection between an added horizontal portion and an added vertical portion, the abscissa is that of the vertical piece and the ordinate is that of the horizontal piece. If the vertical extension was made first, the absence of the horizontal level's bundle on that earlier grid forces the horizontal rectangle to lie wholly in its rich row. This is the symmetric deletion argument. All comparisons take place in the reference tree, before any changes of order in the search.

\end{proof}

\paragraph{From unweighted isolation to weighted loss.}
This is the only use of \(\mathcal S(p,B)\) in the transfer proof. Let \(S_0\) be the remaining packing and \(D_0\) a common denominator of its positive weights. If \(S_0\) is empty there is nothing to prove. For each of the three segments of \(R\in S_0\) make \(D_0w(R)\) nearby parallel copies, as in Kisfaludi-Bak~\cite[Lemma~3.2]{K}. Translate each segment only perpendicular to its supporting line. Choose all parallel supporting lines distinct. Use displacements smaller than one third of the minimum distance between distinct original segments and from the segments to the frame. Further reduce the displacements so each horizontal copy stays inside its own vertical gap and all transverse coordinates remain in the specified neighborhoods and inside the rectangle's corresponding projection. This is possible by finiteness and strict inequalities in Lemma~\ref{extensions}. The longitudinal endpoints do not change. The resulting copies satisfy every hypothesis of Definition~\ref{property}.

Apply the property once to the whole family. A copy is certified if it belongs to the subset injected into distinct leaves. Delete \(R\) if any one of its three segments has no certified copy. Writing \(D_{\rm lost}\) for the set of deleted rectangles, we obtain
\[
 D_0w(D_{\rm lost})\le \#\{\text{uncertified copies}\}
 \le \frac{3D_0w(S_0)}{100p}.
\]
Indeed each deleted rectangle accounts for at least one full group of \(D_0w(R)\) missing copies, and these groups are disjoint. The lost weight is at most \(3\OPT/(100p)\). Keep one certified copy per segment of each surviving rectangle. The three representatives of one rectangle may lie in different leaves. Neither the copies nor the tree are enumerated by the algorithm.

\paragraph{Preparing a binary subdivision for projection.}
Call this dissection the guide. Every original boundary misses all retained copies. A copy strictly inside its leaf lies in the interior of every ancestor. A node outside that chain has interior disjoint from the leaf interior and is the closure of its interior, so it cannot touch the copy. This argument also applies to regions with holes or several components.

At a node with many children, group its children into two subunions and repeat until the individual children are reached. Each resulting split uses only the \(O(B)\) supporting lines of the original step. Along any new boundary, split at the endpoints of the original sides so that every piece is covered by one original side. These boundaries still miss all retained copies. Suppress unary nodes.

For a chosen refinement grid subdivide each original leaf by recursively bisecting the list of grid columns and then the list of rows, using their intervening grid lines. At any time the region is the two-dimensional part of the leaf intersected with one closed box, with closure taken as in Definition~\ref{property}. Ignore empty parts. A new split uses only the leaf lines, four box sides and a cutting line, hence \(O(B)\) supporting lines. Every new piece of boundary lies in that closed leaf and can meet at most one retained copy, by injectivity and strict containment. Intersections with grid boxes may be disconnected, which is allowed. The same certified copies serve all reference entries, although the final box cuts may differ from one grid to another.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\definecolor{blueedge}{RGB}{20,70,139}
\definecolor{cutcolor}{RGB}{176,66,34}
\fill[teal!10] (6.2,0) rectangle (10.4,3.8);
\draw[gray!65] (0,0) rectangle (11.8,3.8);
\foreach \x in {1.8,3.5,4.7,6.2,10.4}{\draw[gray!65] (\x,0)--(\x,3.8);}
\draw[blueedge,fill=blueedge!8,thick] (1,0.65) rectangle (7.5,3.2);
\node[blueedge] at (1.38,2.85) {\(R\)};
\draw[blueedge,very thick] (1,1.85)--(7.5,1.85);
\draw[blueedge,very thick,densely dashed] (7.5,1.85)--(10.25,1.85);
\draw[blueedge,very thick] (3.45,0.65)--(3.45,1.69);
\draw[blueedge,very thick] (3.55,2.01)--(3.55,3.2);
\draw[cutcolor,thick,dashed] (8,0.22)--(8,3.5);
\draw[cutcolor,thick] (6.2,0.22)--(6.2,3.5);
\draw[cutcolor,thick,->] (7.95,2.62)--(6.25,2.62);
\fill[cutcolor] (8,1.85) circle (2.1pt);
\node[cutcolor,below] at (8,0) {\(x\)};
\node[cutcolor,below] at (6.2,0) {\(g\)};
\node[above] at (8.3,3.8) {rich column};
\end{tikzpicture}
\caption{The original vertical edge at \(x\) misses \(R\). Rounding it to \(g\) would cut \(R\). The horizontal extension forces the original edge to meet a segment at the marked point. The two vertical parts leave a short gap to keep all three segments disjoint. The offsets are exaggerated.}
\label{fig:guard}
\end{figure}
\begin{lemma}[Projection to any refinement]\label{projection}
Fix a last-level reference entry \(A\) and put
\[
 v_A=u_A+\max\{\theta_i(A_i):\text{reference phases open at this entry}\}.
\]
On any refinement of its grid using full-grid lines, there is a binary subdivision down to elementary cells with the following property. At a split the boundaries involved are made of \(B^{O(1)}\) straight pieces, counting collinear subdivisions when needed. Each such piece meets surviving entry rectangles of weight at most \(3v_A\) apart from at most eight rectangles. The assertion holds for subsegments as well.
\end{lemma}
\begin{proof}
On each axis sort all guide coordinates together with the refinement grid coordinates. Map each coordinate to a nearest refinement line, resolving ties towards the smaller coordinate. This map is nondecreasing and fixes the grid. In the sorted list, for any consecutive grid lines \(g<g'\) there is exactly one consecutive pair whose images are \(g,g'\). All other intervals between these two grid lines collapse. Taking products, each open target cell has a unique source cell of positive area in the common arrangement. Label it by the branch of that source cell and take closures of unions of target cells. This gives nested regions with sibling interiors disjoint. Since the final box cuts separated the target cells before projection, every nonempty final leaf is one elementary cell.

For two neighboring target cells with different labels at a split, traverse the intervening collapsed columns or rows between their source cells. Some consecutive source cells change labels, so an original boundary projects onto their common side. The same argument at the frame uses the empty exterior label. For a fixed split, subdivide the images at the projected endpoints and crossings of its own sides. Between these events the covering original sides are constant, so every resulting piece can be assigned to one original side. The \(O(B)\) supporting lines of this split give \(O(B^2)\) pieces, independently of the size of the common arrangement. Suppress empty children and unary steps. Choose the neighborhoods in Lemma~\ref{extensions} much smaller than the minimum spacing of the full grid.

As in Figure~\ref{fig:guard}, consider an original vertical edge at \(x\) projecting to a line at \(g\). Among rectangles meeting its image, those containing \(g\) but missing \(x\) have a projection endpoint between them. The displacement is within one reference column. In a nonrich column these exceptions cost at most \(u_A\). In a rich column their horizontal segments extend across the displacement to \(x\), unless \(x\) lies in the far line's neighborhood. In this last case \(x\) rounds to that line and no input endpoint is between the two. The same observation applies if \(x\) is already a grid coordinate. Consequently the horizontal segment of every other encountered rectangle reaches \(x\).

For this last inference, write \(I=(l,r)\) for the open reference column. Nearest-line rounding fixes \(l,r\), so the motion cannot pass either of them. If \(g<x\) and a projection containing \(g\) misses \(x\), its right endpoint lies in \((g,x)\), since \(g\) is off the input endpoints. Suppose the column is rich. The extension from that endpoint goes towards \(r\). In this case the choice of neighborhoods ensures that a point in the neighborhood of \(r\) rounds to \(r\) on every refinement. Thus the extension reaches \(x\). The case \(x<g\) uses the left endpoint. This argument also covers an original guide coordinate equal to an input endpoint by using the closed projection when testing whether it misses \(x\).

Of these rectangles at most two meet an endpoint of the image edge. Every other rectangle meeting the projected piece has its entire vertical projection between the endpoints of that piece, since it contains \(g\) in horizontal projection and misses the two endpoints. In particular its horizontal level is in the projected span. If a level lies outside the original span, it lies between an endpoint coordinate and its image. For each of these two displacements the rectangles wholly contained in the corresponding reference row have weight at most the maximum open threshold. Any other such rectangle crosses one of the two row boundaries and contains \(g\) in projection, giving at most two exceptions per displacement. The original edge meets at most one surviving horizontal segment. The rectangles in this count are those meeting the projected piece, even if the original piece is only one part of a longer collinear boundary. This proves the vertical assertion.

For a horizontal edge at height \(y\) use the same argument with the roles of the axes exchanged. First set aside the at most one object whose gap contains \(y\). For each other object the part to use is uniquely determined by whether \(y\) is above or below its gap. Use its abscissa throughout the span argument. The two parts can have different abscissae, and only the chosen one matters. Counting in either direction gives at most two exceptions at the image endpoints, four at the strip boundaries, one at the original edge, and one for the gap. If \(\theta\) is the largest open threshold, the remaining weight is at most \(u_A+2\theta\le 3v_A\). This proves the claim.
\end{proof}

\section{Subdividing a grid surface with short paths}\label{paths}
We record the topological details because a face adjacent to many excluded cores would invalidate the cost estimate. View a set of grid squares glued across shared edges as a surface. Split diagonal contacts into distinct sectors. A slit cuts the gluing along a path and gives two copies of that path on the boundary. All surfaces used below are made by cutting planar grid domains along simple grid paths or cycles. The interior of each connected surface embeds in the plane and the surface has genus zero. Boundary lengths in this section count turns or marked intervals, never the number of grid edges.

Call a path short if it uses at most \(B^{O(1)}\) subsegments of straight pieces from a \emph{single} split of Lemma~\ref{projection}, or a constant number of elementary cell edges. A unit grid edge has the same load property as in Lemma~\ref{projection}. In fact objects meeting it contain an endpoint or are wholly in the corresponding strip. We may include a formal first split with the frame as boundary.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.53cm,y=.53cm,every node/.style={font=\small}]
\foreach \tx in {0,13}{
 \begin{scope}[shift={(\tx,0)}]
 \fill[teal!7] (0,0) rectangle (10,7);
 \draw[gray!40] (0,0) grid (10,7);
 \draw[thick] (0,0) rectangle (10,7);
 \draw[thick,fill=white] (4,3) rectangle (6,5);
 \node at (5,4) {\(Q\)};
 \node at (-.55,3.5) {\(P\)};
 \end{scope}
}
\draw[blue!70!black,very thick] (0,2)--(3,2)--(3,4)--(4,4);
\fill[blue!70!black] (0,2) circle(3pt) (4,4) circle(3pt);
\draw[blue!70!black,very thick] (15,1) rectangle (21,6);
\draw[orange!70!black,thick,densely dashed,->] (12.65,2.5)--(16.5,2.5)--(16.5,3.5)--(17.35,3.5);
\node[below] at (5,-.35) {Joining path};
\node[below] at (18,-.35) {Separating cycle};
\end{tikzpicture}
\caption{The two outcomes for an annulus. At left, cutting duplicates the joining path and opens the annulus into a disk. At right, the dashed dual path from \(P\) to \(Q\) crosses the blue cycle once. Each piece after the cut still has a hole. Progress here is measured by the distribution of boundary contacts.}
\label{fig:holes}
\end{figure}

\begin{lemma}[Paths and holes]\label{hex}
Let \(C\) be a connected grid surface as above.
\begin{enumerate}
\item Given any two distinct boundary components, there is a short path joining some two different boundary components with interior in \(\intr C\), or a short simple cycle in \(\intr C\) separating the given two components.
\item On one boundary component, mark \(m\ge 100\) unit intervals on the boundary, with multiplicity at most two per edge. Either a short path joins different boundary components, or there is a short simple path with interior in \(\intr C\) between two boundary vertices such that both boundary portions have at least \(m/10\) marks.
\end{enumerate}
\end{lemma}
\begin{proof}
Restrict the subdivision of Lemma~\ref{projection} to the squares of \(C\). At one split use the graph formed by the boundaries of the parent and both children in \(C\). For the interior edges separate the ends incident to the boundary, so paths through a boundary vertex are broken there. Every connected interior piece has polynomially many straight parts after suppressing straight degree-two vertices. In fact all bends and branches in the interior are at intersections of the polynomially many supporting lines. Interior points are not duplicated by cutting the surface. A component with no such bend or branch is straight. This proves the shortness assertion for any simple path in a piece, independent of the number of times a line enters \(C\).

For the first part, illustrated in Figure~\ref{fig:holes}, take two different boundary components \(P,Q\). Use arithmetic modulo two. Choose a dual path from \(P\) to \(Q\) through cell centers, crossing grid edges transversely and starting and ending through one boundary edge each. A closed edge set has a parity given by its intersections with this path. Suppose neither conclusion holds. At any split no connected component of the boundary graph, including the boundary edges present, can touch two different boundary components of \(C\). Otherwise a subpath gives the first conclusion. Every even subgraph strictly in the interior has parity zero, since an odd one decomposes into cycles including a simple cycle separating \(P\) from \(Q\). Such a cycle belongs to a single interior piece.

For a region in the subdivision compute the parity of its boundary, omitting all connected components of that boundary touching \(Q\). This value is additive at a split. To check this, work separately inside each connected component of the full graph of the split. Boundaries are read as even edge sets on the surface, using separate copies of slit edges. The boundary of a union is the symmetric difference of the two boundaries when the square interiors are disjoint. In a component not touching \(Q\) the shared edges cancel. In a component touching \(Q\), every constituent boundary component not touching \(Q\) is entirely interior and has parity zero. Thus both contributions are zero there. At the root the value is one, from \(P\). At a single square it is zero, since a dual path meets the square boundary evenly, or its entire boundary is omitted. This is a contradiction.

In the second part give all other boundary components the constant value zero. If any interior piece joins the marked component to another we are done. Assign the marked boundary vertices points of the circle \(\mathbb R/\mathbb Z\) by cumulative mark count divided by \(m\). Adjacent boundary values differ by at most \(2/m\) and the map winds once on that component. If no required path exists, all boundary contacts of any connected piece on the interior vertices at a split have pairwise circular distance less than \(1/10\). The same holds for any single interior edge with both ends on the boundary. Give all vertices of an interior component a common value chosen from the contacts, or any value if there is none. Traverse an oriented edge using the shorter circular increment. The increment on every edge has magnitude less than \(1/4\). The sum around boundaries is additive at a split by cancellation. It is also independent of the split used to color a given region. Along a stretch between boundary vertices with internal vertices off the boundary the increments sum to the unique short increment between the fixed ends, since only the first and last increments can be nonzero. Closed walks missing the boundary contribute zero. Use the usual oriented boundary edge sum at contacts. Thus the root has sum one whereas any unit square has integral sum of absolute value strictly below one. This contradiction proves the second part.
\end{proof}

\begin{lemma}[Cells with boundedly many contacts]\label{bounded}
Start with a mask of \(a\) turns, \(l\) disjoint designated cores as whole cells, and a set of \(z\) distinct marked grid vertices strictly inside the mask. Assume a subdivision with the property of Lemma~\ref{projection}. Let \(h_0\ge2\) be an integer. One can partition the remaining area into
\[
              O\big((a+l+h_0)B^{O(1)}\big)
\]
connected cells with the following properties.
\begin{enumerate}
\item Each noncore cell has \(B^{O(1)}\) boundary pieces. Each boundary piece is on the old boundary, on a core, or short in the sense above.
\item Each noncore cell is side-adjacent to only an absolute constant number of different cores.
\item Markers are assigned to incident cells. A noncore cell receives at most \(O(1+z/h_0)\) markers. Markers at cores can instead be assigned to a core.
\end{enumerate}
\end{lemma}
\begin{proof}
Assign each marker to one incident elementary square, choosing a core when appropriate. A square gets at most four. Initially work in the mask with the cores removed. This has \(O(1+a+l)\) boundary turns, components, holes and maximal contact intervals with a fixed core. This follows by drawing the disjoint cores as rectangles wholly in the mask. Touches with the old boundary require an endpoint or collinearity. A contact interval means a maximal run of boundary edges with the same core on the other side.

We first limit the number of core contacts per cell.
Call a boundary component active if it has a contact. If two components are active, apply the first part of Lemma~\ref{hex} to them. A slit joining boundary components reduces their number by one. A cycle separating two active components introduces two new inactive boundary curves and splits the surface into two parts each with an active component. Such a cycle does not itself reduce the number of holes. Instead, the sum over surfaces of the excess of the number of active curves over one decreases by at least one, taking the positive part. Hence at most linearly many such cycles and consequently linearly many joining slits occur. In these counts a cut follows grid edges and disjoint interiors, splitting the local sectors at its ends.

Continue independently on each resulting surface. When there is just one active boundary with at least \(100\) contact intervals, mark one edge per interval. Apply the second part of Lemma~\ref{hex}. A path to a different boundary consumes one of the available holes. Otherwise the path cuts the surface into two parts, each retaining at least a tenth of the marks on the selected boundary. This uses genus zero. The other boundary components are distributed intact. At most two contact intervals split, so the sum of the numbers of contacts increases by at most two. The sum of the positive parts of the contact counts minus four drops by at least two at each such separation and can increase by only a constant at each joining slit. There are thus \(O(1+a+l)\) operations in all. Additional cuts cannot create an adjacency to a new core, since cores remain outside the interior of every surface.

\paragraph{Bounding the complexity of each cell.}
Here are details ensuring a uniform polynomial bound even on a face with many inactive boundary components. Let \(J\ge 100\) bound the number of pieces of any one of the short paths or cycles produced by Lemma~\ref{hex}, and the number in a node boundary of the subdivision. We can take \(J=C B^4\) with an absolute constant \(C\). Indeed, a split before or after projection uses \(O(B)\) lines. Subdividing on their common arrangement gives \(O(B^2)\) elementary straight pieces. Each such piece can acquire extra ends when clipped to a surface. A simple path through one interior component can only pass from one piece to another at their original endpoints or intersections, since the path stops on reaching the surface boundary. This gives the stated conservative bound. In the following, joining slits are chosen among paths with this bound, including subsegments of single guide edges. Count turns with multiplicity on the cut surface, counting a slit tip of angle \(360^\circ\) twice. Include changes between old, core and short boundary pieces, and endpoints of the original straight pieces even if collinear. Consecutive collinear sides can be merged when the merged side is still a subsegment of the same original piece. Use complexity
\[
           M_C=\text{number of these incidences}
                    +100J\cdot\text{number of holes}.
\]
It sums initially in this stage to \((1+a+l)B^{O(1)}\). If necessary distribute marks for coincident incidences over a unit edge with bounded multiplicity. For the circle proof repeated marks of any absolute constant multiplicity are harmless when the threshold is increased.

Work only on surfaces with \(M_C\) above a large polynomial threshold to be fixed. When a short joining slit exists, make it. It adds at most \(10J\) incidences and consumes a hole. Otherwise, when one boundary has more than \(10^5J\) incidences, apply the circle argument with its incidences as marks. Both parts inherit at least \(100J\) incidences, allowing for the two endpoints. The total complexity increases by at most \(10J\), since the holes are distributed between the two pieces. 

In the remaining case every boundary component has \(O(J)\) incidences and no short path joins different components. Each straight piece of a guide boundary can meet only one boundary component of \(C\). Indeed between consecutive contacts with distinct boundary components the line must somewhere pass through the interior from one component to another. A passage through the exterior cannot join different components of the boundary of a connected planar surface. This last assertion also holds at slits. To see it, take disjoint simple collars just inside each boundary curve. The portions of the plane on the outside of these collars are disjoint by the Jordan curve theorem and connectedness of the remaining interior. Two local boundary sectors with the same plane position therefore belong to the same boundary component. Subdividing a line at its contacts and collinear portions now proves the claim. In particular clipping a node boundary to \(C\) creates only \(O(J^2)\) edges and endpoints, including those on the old boundary.

Place a marker in an incident elementary square for each complexity incidence and \(100J\) markers next to each inner boundary. Each square receives \(O(J)\) markers. In the binary subdivision find a node carrying between \(M_C/3\) and \(2M_C/3\) markers by following a child with more than \(2M_C/3\) as long as one exists and then taking the larger child. Split \(C\) by that node and take connected components on the two sides. There are \(O(J^2)\) new boundary pieces. All untouched boundary components persist on the side of their markers, except that an outer boundary need not stay outer. The number of touched components, new components and changes of outer boundary is \(O(J^2)\), by the clipped edge bound. Thus the sum of child complexities is at most \(M_C+O(J^3)\) and each is at most \(2M_C/3+O(J^3)\).

For clarity, let \(E\) bound the \(O(J^3)\) additive terms and be at least \(100J\). Use threshold \(100E\). The sum of \(\max\{0,M_C-4E\}\) over the current pieces drops by at least one at every operation on a surface above threshold. This follows directly for a slit. For a circle cut, if only one child exceeds \(4E\), the other inherited at least \(100J\), more than the added \(10J\). If two children exceed \(4E\), the extra subtraction covers the increase. For a node cut use either the two subtractions or the bound on the largest child. This proves a polynomial per-cell bound and the stated linear dependence on initial size. The number of resulting components is also bounded since each operation creates at most polynomially many.

\paragraph{Distributing markers.}
Finally if a cell carries more than \(t=12+z/h_0\) of the original markers, use the same binary node argument for these markers to split it with at most two thirds the count on each side. Its own boundary already has polynomial complexity, so overlaying the node costs \(B^{O(1)}\). Immediately repeat the preceding complexity reduction on the components, at a cost of \(B^{O(1)}\) per split. This cannot increase any child's marker count. There are \(O(1+z/t)\) marker splits. For example group splitting nodes by counts in the intervals \((t(3/2)^j,t(3/2)^{j+1}]\). In each interval the nodes have disjoint marker sets, and the geometric sum gives the bound. This proves the lemma. If a slit has both sides in the same final cell one may glue it again. The resulting grid masks have no larger boundary description.

The same construction lets us impose a constant number of additional nonnegative measures on noncore elementary squares, each of total at most one with individual square mass at most \(C'/h_0\), for a fixed constant \(C'\). To see this, add the measures and repeat the marker-splitting step on cells exceeding \(3C''/h_0\), where \(C''/h_0\) bounds the combined mass on a square. The same geometric count gives \(O(h_0)\) splits. We obtain \(O(1/h_0)\) of each measure per noncore cell. Earlier marker bounds and the bound on distinct core contacts persist on taking subsets.

\paragraph{Quantitative count.}
A bound sufficient for later use is \(O((1+a+l+h_0)J^7)\) cells, each of complexity \(O(J^3)\). Indeed the first reduction starts with total complexity \(O((1+a+l)J)\) and creates \(O(J^2)\) children per operation. The threshold is \(O(J^3)\). A later split of one such small cell overlays \(O(J^3)\) sides with \(O(J)\) sides, creating \(O(J^4)\) incidences and components in total. The new sum of complexities, including the hole penalties, is \(O(J^5)\). The reduction after this split therefore creates \(O(J^7)\) cells. There are \(O(h_0)\) such splits for all the marker and measure bounds together.
\end{proof}

\section{Reordering a last-level phase}\label{reorder}
We now work within a last-level reference entry \(A\) on an arbitrary refinement of its grid. The goal is to separate the retained objects into their reference exits. A single cut of the reference tree might need far more than \(k\) corners. We use its exit corners to decide where progress is needed and the projected guide to limit the cost of making this progress. The search mask need not equal the reference mask. We require only that the assigned comparison objects belong to both entries. The reference exits and direct selections are fixed. In this section a terminal means one of those reference direct selections. Mark all distinct turns of the reference exit floors and corners of the reference terminal cores. Only markers strictly in the current search floor count. Write \(z\) for their number. The number of terminals still assigned to the search state is at most \(z\), since each such terminal strictly contains its reference core and all these cores are disjoint.

At a node write \(S\) for the remaining assigned packing, with ties in weight ordered by index. Here \(k=qP\). Let \(q_0=\lfloor\delta b\rfloor\) for a sufficiently small fixed constant \(\delta\) for this separator, and \(a=q_0^2\). Choose the power in \(q\) large enough that \(k\ge a\) and \(\sqrt k\) dominates \(b\) times the fixed polynomials in \(B\) below. We balance the measures of Lemma~\ref{capped} twice. The cap at rank \(a\) pays for discarded holders. The cap at rank \(k\) pays for crossings of the other rectangles.

\begin{lemma}[One search step]\label{searchstep}
Suppose the input mask has at most \(C_3 k\) turns and at most \(b\) exclusions, for a fixed absolute \(C_3\). If \(z>k\) we can decrease the number of interior markers in each child to at most \(z/2\). When \(z\le k\) we can instead halve the number of assigned terminals in each child. In both cases each child has at most \(k\) turns and at most \(b\) exclusions. At most \(b\) objects are selected directly, and there are at most constantly many children. For a constant \(C\) depending only on the fixed mask factor \(C_3\) the lost weight is at most
\begin{equation}\label{searchloss}
                  C\left(N_a(S)+B^{C_7}N_k(S)+k v_A\right),
\end{equation}
where one can take \(C_7=28\). For each \(j\in\{a,k\}\) with \(N_j(S)\ge\sqrt{k}\,v_A\), each child has at most a quarter of the parent mass \(\nu_j(\cdot,S)\).
\end{lemma}

\begin{proof}
Designate as holders the old exclusions and all of the first \(k\) members whose weight exceeds \(v_A\). In the second case also designate every assigned terminal, at most \(k\) more. Such terminals have reference cores, hence also refinement cores. Other designated objects have cores by the strip bound. Every other assigned rectangle has weight at most
\[
                            v_A+w_k(S)\le v_A+N_k(S)/\sqrt{k}.
\]
Use Lemma~\ref{bounded} with \(h_0=k\). Place a marker at a core if its vertex belongs to the closed core, and otherwise assign it as in that lemma. No counted marker is at an old excluded core. A new holder's core is strictly inside its actual rectangle. Unless that rectangle is a reference terminal, its interior is strictly inside one reference exit floor and contains no marked vertex. A terminal core might receive many markers, including junctions along its sides. If the core is charged we remove its whole cell from the child floors, also when the terminal is discarded. This point is essential.

\paragraph{Masses of rectangles in the noncore area.}
For each of the two indices \(j\) for which \(N_j(S)\ge\sqrt{k}\,v_A\), place the normalized \(\nu_j\) mass of each new holder on its core. Assign each other member's mass to one elementary square meeting it. Each such member weighs at most \(\max\{v_A,w_k(S)\}\le N_j(S)/\sqrt{k}\) since \(j\le k\). In one elementary square at most four members can meet grid vertices. Every other member meeting the square is contained in its row or column, so their combined weight is at most \(2v_A\). Therefore the total normalized mass from nonholders assigned to a square is at most
\[
                    4/k+(2v_A)^2/N_j(S)^2\le 8/k.
\]
Use the additional measures in Lemma~\ref{bounded} so that each noncore cell has \(O(1/k)\) of each such mass. This refinement uses only a polynomial factor in \(B\) and absolute constants.

Use the side-adjacency graph and core corner vertices as in Lemma~\ref{onestep}. Contracting connected sets of elementary cells in a planar drawing proves planarity even when a cell was formed using slits. Every side contact of a designated rectangle with a noncore cell is a side adjacency to its core, since the protrusion has width less than one grid unit. The other possible contacts are the four diagonals. At any one noncore cell, the number of distinct side contacts is bounded by an absolute constant by Lemma~\ref{bounded}. The number of diagonal contacts could be larger. A diagonal-only contact at a grid corner has at most two intervening elementary squares, each adjacent by a side to the core. To handle these contacts without any degree assumption, isolate as a separate unit cell every diagonal position outside the cores. There are \(O(k)\) such positions, and removing one square from a cell creates at most four connected parts. Within any one old cell at most \(O(B^{O(1)})\) of the positions occur unless a position lies along a straight boundary edge. In the latter case the adjacent core occupies the opposite quadrant at a point of that edge and hence shares a side with the cell there. In detail, if the two open quadrants on the cell side are both occupied by this cell, one has a side in common with the opposite core. There are only constantly many such adjacent cores. At boundary turns use the polynomial bound on turns. The extra edges are unit edges, the number of cells remains \(k B^{O(1)}\), and marker counts cannot increase. Thus diagonal charges at any vertex now have bounded multiplicity.

For planarity one may first work with elementary squares, before any contraction. Draw a vertex at each square center, with segments to side midpoints and to those corners that are core corners. Glue the two segments at each shared midpoint and identify the incident segments at each marked corner. In a square these segments meet only at the center. Contract a tree of side adjacencies spanning the squares of each final cell, leaving the corner vertices separate. Loops and repeated edges may be deleted. In particular a diagonal incidence still has a two-edge path through its corner, regardless of holes in the cell.

Use the costs of Lemma~\ref{onestep}, with \(q\) there replaced by \(q_0\). Protect the new holders among the first \(a\) members of \(S\). The others have cost \(w(J)/N_a(S)\), whether or not this particular mass is being balanced. Use the same rule for cores and diagonal contacts. For \emph{every pair} of side-adjacent holders of a common noncore cell, choose one such cell to receive the smaller cost. The simple graph of these pairs has bounded degeneracy. Indeed, for any subset of \(l'\) cores, the bipartite graph to common cells is planar. Cells incident to exactly two of the subset give \(O(l')\) distinct pairs by suppression after keeping one per pair. Cells incident to three or more of the subset number \(O(l')\) by the bipartite planar edge bound and each generates only constantly many pairs. This proves the claimed degeneracy and bounds the sum of squared costs by an absolute constant as before.

Use as masses the original turns divided by \(C_3 k\), old exclusions divided by \(b\) and the normalized masses just described. In the first case add the marker counts divided by \(z\), and in the second add one unit per assigned terminal divided by their number, on their cores. Apply the separator and grouping argument with every resulting group of sufficiently small constant mass. At most \(B^{O(1)}\sqrt{k}\) cells are removed. Charge holders and select or discard the charged new holders as before. Discarding charged unprotected holders costs \(O(N_a(S))\). For every charged core, whether or not its vertex was removed, exclude its full cell from all child floors. Retain the required exact exclusions in all children for direct selections and charged old exclusions. The number of charged unprotected holders can be large if a low cost is used, but the number of distinct labels per removed vertex is bounded. Hence only \(B^{O(1)}\sqrt{k}\) core cells are affected.

Assign each removed noncore cell meeting uncharged holders to their common group. The chosen-pair rule guarantees consistency, exactly as in Lemma~\ref{onestep}. Put all other removed noncore cells in one additional group. Here the objects strictly inside such a cell can be kept. Discard only nondesignated members crossing their boundaries. Such a member cannot cross an old boundary or a designated core. By Lemmas~\ref{projection} and~\ref{bounded}, the cost is at most
\[
             B^{O(1)}\sqrt{k}\,(v_A+N_k(S)/\sqrt{k}).
\]
In detail, there are \(O(kJ^7)\) cells. Isolating diagonal positions adds \(O(k)\) cells in total and at most \(O(J^3)\) new sides to any one cell. The separator meets \(O(\sqrt k J^{7/2})\) vertices. Their cells, and the constantly many charged cores per vertex, have \(O(\sqrt k J^{13/2})\) pieces in all. This is \(O(\sqrt{k} B^{26})\). With \(q\) at least a large constant times \(B^{64}\) we have \(\sqrt k\ge C b B^{28}\) for any required fixed \(C\), since \(B\ge p\) and \(b=O(p)\). This proves the required estimate in~\eqref{searchloss}. Every other nondesignated member belongs to one group by side connectivity. Core cells are wholly inside their actual objects, so the removal of even a discarded core does not affect a different witness object.

There is a distinction between the two kinds of removed vertices. A removed auxiliary corner carries no assigned square. A removed noncore cell can carry mass even after its reassignment. For the latter, if an uncharged holder touches the cell, every such holder is in the same surviving group. Indeed diagonal contacts would have charged their labels, and for any two side contacts the chosen common cell still supplies a two-edge connection. For cells without such a holder the additional group is allowed to be empty. A nondesignated rectangle meeting a removed cell and its complement in positive area crosses that cell's boundary, so was discarded. If it stays in the cell, its mass moves with the cell. All rectangles avoiding the removed cells use a side-connected set of surviving cells and hence keep their original group. These observations justify counting only the reassigned noncore cells in the following estimates.

The turn accounting of Lemma~\ref{onestep} applies with the sum of the boundary complexities of the removed and reassigned cells and the affected cores in place of their count. This sum is \(B^{O(1)}\sqrt{k}\), less than \(k/4\) with the chosen power for \(q\). The surviving corner masses and exclusion counts are made sufficiently small by the group threshold and then \(\delta\). Child floors are nested and disjoint. In the first case every marker strictly inside a child floor was strictly inside the parent floor. Its chosen cell is assigned to that child, since every incident elementary square is present there. In particular a grid point in a removed core, including a point on the edge of that core, cannot remain strictly inside the child floor. Charged core cells no longer contribute. The increase over the surviving group mass due to reassigned noncore cells is bounded in absolute count by
\[
                B^{O(1)}\sqrt{k}\,(1+z/k)\le z/4
                   \qquad (z>k).
\]
Choosing the group mass small gives the desired halving. In the second case any remaining terminal has a surviving uncharged core and the terminal masses give halving directly. For each of the two normalized weight measures used, the reassigned noncore cells add at most \(B^{O(1)}\sqrt{k}\,O(1/k)\le 1/8\) to a group's mass. A holder assigned to a child has an uncharged core in the surviving group, and other assigned objects either stayed in their original group or used a reassigned cell. Taking the initial group masses at most \(1/8\) proves the weight claims.
\end{proof}

\begin{corollary}[Total cost of the two weight terms]\label{sumtop}
Over all uses of Lemma~\ref{searchstep}, the part of~\eqref{searchloss} for indices satisfying the balance condition sums to
\[
              O\left(\frac1b+\frac{B^{C_7}}{\sqrt k}\right)\OPT.
\]
The part for indices at nodes where the condition fails is \(O(k v_A)\) per such node.
\end{corollary}
\begin{proof}
For each index separately apply Lemma~\ref{capped} to exactly the nodes satisfying its condition. The assignments are disjoint among children even at other steps of the search. If the condition fails for an index, its norm is below \(\sqrt{k}\,v_A\). Use \(B^{C_7}\le\sqrt{k}\). The symbols \(a,k\) in this argument refer to the same two fixed ranks at every last-level search step.
\end{proof}

\section{Clipping, state sizes and the full comparison}\label{finish}
\begin{lemma}[Cutting along the reference exits]\label{clip}
Suppose the current floor has \(a\) turns. We are given an interior-disjoint family of reference floors on the current grid with at most \(m\) distinct turns strictly inside the current floor. Assigned objects lie strictly inside the current floor and each lies strictly in a member of the family. Then we can separate them according to their reference floors by binary steps whose masks have \(O(1+a+m)\) turns, keeping the old exclusions. The bound includes a further \(O(1)\) turns per old exclusion. The number of steps needed can be bounded by a fixed polynomial in the two input boundary sizes, counting all the reference turns in the second size.
\end{lemma}
\begin{proof}
Use only the two-dimensional parts of intersections. Split interior components first, one at a time. A union of some initial components has at most the initial number of turns, since distinct components can meet only at diagonal contacts, where each contributes a separate turn. In the interior, every turn or junction of the interfaces is a reference turn. At an interior straight segment with no marked endpoint in the interior, continue it to both sides of the current boundary. More precisely, take all maximal straight portions between turns, junctions and the current boundary. Those having both ends on the boundary and no interior event are pairwise noncrossing chords. Use these chords first. Insert them successively, actually splitting a connected piece only when it disconnects, and retaining earlier slits for purposes of deciding the components. Each such event is binary. The two sides of a slit in the same component may be glued for a mask description. Indeed a slit has zero area. When faces are finally separated, their closed masks have disjoint interiors and no assigned object meets a slit.

At every stage the number of reflex corners of a single resulting component is at most the initial number. Indeed a cut ending on a straight side only makes convex corners, and all chords have disjoint relative interiors. More formally at a straight old boundary vertex no subset of the two occupied adjacent quadrants yields a reflex corner. At an interior vertex the chord pattern is absent or straight. A reflex corner requires an old reflex corner. For an edge-connected grid region, splitting diagonal boundary contacts into sectors, the number of convex turns minus the number of reflex turns is at most four by the turning formula. This bounds the turns of a component by \(2a+4\). After the chords, at most \(4m\) other maximal interface pieces remain, since each has at least one endpoint at an interior event. In each component group their incident faces in any binary order. A turn of a subunion must be an existing boundary turn or one of the endpoints or junctions of the remaining pieces. A slit that did not separate the component may now also contribute its endpoints. There are only \(O(1+a)\) such slit sides per component. Indeed each joining slit consumes a hole, and a separating chord creates two new boundary arcs. To see the bound, contract the faces of the chord subdivision to vertices and use one dual edge per chord. Edges not needed for a spanning tree number at most the original number of holes. A chord whose two sides belong to one final face yields a loop in this graph. Thus the same turn bound holds after these last subdivisions. Retain the old exclusion cores with every mask. Assigned objects do not meet the interfaces by hypothesis. All numbers of faces and chord positions are polynomial in the total original boundary size, by overlaying the two finite descriptions.

For the dual count, let \(e\) chords produce \(f\) connected faces in one initial component with \(h\) holes. Cutting a genus-zero surface along a proper simple arc either joins two boundary circles, decreasing the hole count by one, or splits one surface into two, preserving the sum of their hole counts. This follows by following the two copies of the arc on the resulting boundaries. Hence \(e-(f-1)\le h\). The face graph is connected, since a path through the original interior can be perturbed to cross chords transversely away from endpoints. Its loops thus number at most \(h\le a\). Only a loop can have both sides in a face that is subsequently subdivided. A nonloop is already on that face's exterior boundary. At a shared chord endpoint use the separate incident sectors, which gives the same count. Finally, a reference interior intersected with the current interior cannot be split across two chord faces within one connected component of that intersection, since every chord lies on a reference boundary. Separating the remaining faces individually therefore gives exactly the interior components needed for the next call.

\end{proof}

\paragraph{Finishing the last-level call.}
Apply Lemma~\ref{searchstep} while \(z>k\), then while any assigned reference terminal remains. The latter loop has at most \(1+\log k\) steps on a path, since at its start there are at most \(k\) such terminals. Interior marker counts cannot increase. Apply Lemma~\ref{clip} with the reference exit floors. No assignment has to be maintained for a reference terminal previously dropped in the search tree. Any reference terminal previously selected in the search tree is protected by the actual open-set tests. For each nonempty resulting part with an assignment we know an associated reference exit, possibly the same one as for other parts. To see the distinction, suppose a straight reference interface crosses three actual pieces. All three can split along that interface. The search now has three separate copies of the reference region on either side. Each continues separately on the objects in its open set. Carry that descriptor separately. We never need to enumerate all the reference exits simultaneously.

There are two different size estimates that will be useful. In one actual last-level call the number of levels of reordering is \(O(D_*+\log k)\) by~\eqref{markbound}. All its steps including clipping number \(2^{O(D_*)}\) over all branches, using Lemma~\ref{clip}. In addition, for a \emph{fixed reference entry} \(A\), across all copies of that entry the total number of applications of Lemma~\ref{searchstep} is at most \(2^{O(D_*)}\). To see this, every initial copy on which the lemma is used has a marker strictly inside its floor. Different copies have disjoint floor interiors. They are reached in incomparable search branches at the same position of the word. Thus~\eqref{markbound} bounds the number of initial copies requiring the lemma. Calls with no markers and no assigned terminals use only clipping. In particular an inherited straight interface may traverse very many copies without a repeated separator charge.

\paragraph{The actual grids and returns.}
The search tree uses the same schedule of phase entries and returns as the reference tree. At a search entry store both its actual descriptor and the associated reference descriptor. Compute the reference grid from its own history as in Section~\ref{reference}. Compute an actual grid that includes the reference grid and is a subgrid of the actual caller grid. In addition to the actual mask and extreme core lines, use Lemma~\ref{strips} with the actual floor family \(A'\) and threshold
\[
                        F(A')2^{-C_4 d_i}.
\]
This is possible by induction, since the current reference grid is a subgrid of its reference caller. Only the reference grids need be ancestor-closed. Actual grids still have \(2^{O(d_i)}\) lines. The additional lines are important when a single reference region is split among many actual calls. They make it possible to charge actual cleanup to actual entry optima.

At a nonfinal level, after the two calls the reference transition has constantly many children and \(O(b)\) direct selections. In the actual state select directly those of these selections still assigned. Subtract their actual grid cores from the floor and include them as exclusions, then use Lemma~\ref{clip} with the reference child floors. The direct selections have cores since they had them on the reference grid. All other assigned rectangles avoid them. Each resulting component has a reference child as its next descriptor. This also applies if a direct selection was already made earlier in the actual comparison, in which case it is no longer assigned and is not selected twice.

Here are explicit budget conventions to avoid growth at successive clips. Take the normal return budgets to be \(k_i\) turns and \(b\) exclusions for an actual call, with smaller constant fractions allowed. At either kind of level, immediately after clipping the actual mask has at most \(C_5 k_i\) turns and \(C_5 b\) exclusions for an absolute \(C_5\). At the internal levels this follows from a starting mask of at most \(2k_i\) turns, the constant number of reference children and the number of direct selections. At the final level use \(C_3=2\) in Lemma~\ref{searchstep}, and \(m\le k\) in Lemma~\ref{clip}. In each piece apply one actual cleanup using Lemma~\ref{onestep} with budgets \(\lceil C_5 k_i\rceil,\lceil C_5 b\rceil\) and a sufficiently small new constant \(\gamma\). Return on the actual caller grid by Lemma~\ref{transfer}. The result fits the normal budgets. The reference descriptor returns independently via its own grid transfer. The relationship required between a reference descriptor and an actual one is only membership of the assigned objects in both open sets. In particular a direct selection during an actual cleanup can cease to be assigned in all later comparisons without any change in the reference tree. The constant \(C_5\) is fixed from the reference construction and clipping before choosing the accuracy constants of the actual cleanup.

\paragraph{Matching a continuation to its reference entry.}
Although the proof fixes an entire reference tree, the algorithm may guess anew at a push. In particular at the second push after a return we try the reference exit accompanying that actual part. No trial needs to specify which other branches chose that same exit. At a local instruction of an earlier level the only available reference information may be the grid. This suffices. The small actual masks just constructed are tried without requiring the reference subdivision itself.
\paragraph{Comparison at a call.}
A precise inductive assertion is that each actual entry can continue with the assigned, still retained subset of its reference entry, subject to the losses accounted for below. The reference entry and its remaining subtree are fixed for the proof. Only the assigned subset varies among actual entries. A local step partitions that subset, apart from selections and discards. Clipping sends each nonempty piece to the corresponding reference exit. After cleanup the assigned subset in each piece still belongs to this exit. A grid transfer preserves the actual open set and the reference open set separately. Thus the assertion holds at the next sibling call or at the caller's final local operations. At a leaf the comparison only needs to account for the surviving selected objects. This induction uses no optimality claim about the reference packing in a search state.

More explicitly, a retained object still to be accounted for follows exactly one actual branch. If it is selected there, its comparison ends there, even when its reference selection is much later in the word. If it is dropped there, no later assigned set contains it. Otherwise its whole rectangle is strictly in one actual child open set, and clipping puts it in the part associated with its reference child. It cannot appear in two assigned sets at a common position, even if the two parts have identical reference descriptions. This is the disjointness needed for the two uses of Lemma~\ref{capped}. The estimates for thresholds use a different fact, namely that all candidate optima of the disjoint entry regions at a fixed position add to at most the global optimum.

\paragraph{Actual cleanup losses.}
At such a cleanup stop if the actual assigned weight is below \((\lceil C_5 k_i\rceil)^2\) times the maximum open \emph{actual} threshold. Otherwise the rectangle strip bound needed for the cleanup holds. The number of descendant operations in any one actual level-\(i\) call is \(2^{O(d_i)}\). In fact a last-level call has this bound as proved above. An internal level has two consecutive calls on each path and can multiply their total branching by at most a polynomial in \(k,b\) from the final clipping and cleanup. Taking logarithms gives a recurrence bounded by \(2 f_{i+1}+O(1+\log k)\) with \(f_T=O(D_*)\), yielding \(O(d_i)\). This bound concerns the comparison tree. It is independent of the constants in the actual grid thresholds. By the argument of Section~\ref{sec:dp}, summing actual optima at fixed positions, early stops cost at most \(\OPT/(100p)\) when \(C_4\) is sufficiently large. The first loss term in~\eqref{loss} again sums to \(O((T+1)/P)\OPT\). At each actual cleanup the weight halves for the continuing assignments and cannot increase between cleanups. The cleanup also balances its own capped mass, so the second loss is \(O(\OPT/b)\) by Lemma~\ref{capped} with the fixed rank used for these cleanups.

Specifically, if \(U_i\) bounds the total number of operations in one actual call over its comparison branches, we may take \(U_T\le 2^{cD_*}\) and \(U_i\le k^{c'}(1+U_{i+1})^2\). The first call creates at most \(O(U_{i+1})\) continuations on each of which we execute the second. Iterating after taking logarithms yields
\[
 \log(1+U_i)\le 2^{T-i}\big(O(D_*)+O(1+\log k)\big)=O(d_i).
\]
Thus~\eqref{wholethreshold} applies with \(C=C_4\) also for actual early stops. This is a bound on the choices used in the comparison. The table may contain other trials with many more branches.

\paragraph{Costs in the reordering.}
Use Corollary~\ref{sumtop} separately for the two fixed ranks. At a node where either rank fails its balance condition, its contribution is included in \(O(kv_A)\). For a fixed last-level reference entry \(A\), the estimate across all copies shows that these terms and the explicit \(k v_A\) terms cost at most \(2^{O(D_*)} v_A\). Recall from Lemma~\ref{projection} that \(v_A\) is the sum of \(u_A=F(A)2^{-C_2D_*}\) and the maximum open reference threshold. For the first part apply~\eqref{wholethreshold} at level \(T\) with \(C=C_2\). For the second part charge the maximizing reference entry. It has at most \(r^{2d_i+1}\) descendant last-level entries, so~\eqref{wholethreshold} applies with \(C=C_1\). Each part costs at most \(\OPT/(100p)\).

\subsection{Choice of constants and total loss}\label{constants}
The following table summarizes the uses of the main parameters. The quantities given in terms of an assigned packing are used only to prove existence.
\begin{center}
\begin{tabular}{@{}ll@{}}
\midrule
Quantity & Role\\
\midrule
\(B\) & bound for the input segment theorem\\
\(q=2^T\) & number of last-level positions, a fixed power of \(B\) up to rounding\\
\(d_i=d/2^i\) & controls the logarithm of the number of grid lines\\
\(k_i=2^i P\) & normal number of turns allowed upon return\\
\(b\) & normal number of exact exclusions upon return\\
\(u_A\) & threshold for extending segments in reference entry \(A\)\\
\(v_A\) & upper bound for the inexpensive part of a projected edge\\
\(N_a(S),N_k(S)\) & norms with caps at two ranks in the assigned family \(S\)\\
\midrule
\end{tabular}
\end{center}
Here is the order in which the fixed constants can be chosen. First fix the accuracy of the reduction of the ordinary budgets, that is, the constant \(\gamma\) in Lemma~\ref{onestep}. This fixes the arity and the constants for the reference steps. The clipping estimate now fixes \(C_5\), and hence the smaller \(\gamma\) used for the last ordinary step before each actual return. Set the input mask factor of Lemma~\ref{searchstep} to \(C_3=2\). Choose its group threshold and then its protection fraction. Increase \(C_{\rm loc}\) to cover the intermediate descriptions and arities of these operations. The constants in the loss bounds are now fixed.

Choose \(B_0\) large and then \(A_0\) large enough relative to \(B_0\) for all ordinary steps, including the ones with enlarged budgets. Choose \(C_q\) large enough to have \(\sqrt k\) dominate every required constant multiple of \(bB^{28}\). Indeed \(\sqrt{k}\ge\sqrt{C_qP}\, B^{32}\), \(B\ge p\) and \(b=O(p)\). This also ensures \(k\ge\lfloor\delta b\rfloor^2\). Since \(H\ge 1+T\), the total of all ordinary separator losses and the balanced terms of the reordering is bounded by
\[
 C'\left(\frac{T+2}{P}+\frac1b+\frac{B^{28}}{\sqrt k}\right)\OPT
                      \le \frac{\OPT}{3p}
\]
by these choices. Here \(C'\) is fixed before \(B_0,A_0,C_q\). The estimates use the same ranks within each application of the forest lemma. The rank for the reference steps need not equal the rank for the actual steps.

Choose \(C_6\) for the counter by the preceding bounds on \(U_i\). Choose \(C_2\) for the small endpoint weights, then \(C_1\) for the reference thresholds including the rich strips, and \(C_4\) for the actual thresholds. The required powers are fixed by~\eqref{wholethreshold}. In particular the factor \(2^{C_2 D_*}\) in counting rich strips is paid only when choosing \(C_1\).

\begin{proof}[Completion of the proof of Theorem~\ref{polytheorem}]
Each chosen reference rectangle is either selected in a true transition or included in one of the charges. Lemma~\ref{sound} gives a feasible packing of at least the value of this comparison. The following table gives the losses in units of \(\OPT/p\). The segment row is counted once because all three representatives of every retained object occur in a single application over the whole reference tree.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Source & Bound\\
\midrule
Discarding very small weights & \(1/8\)\\
Early stops in the reference and actual trees & \(2/100\)\\
Objects wholly in rich strips & \(1/100\)\\
One use of the segment dissection, three segments per object & \(3/100\)\\
The two parts of the \(v_A\) estimate & \(2/100\)\\
Ordinary separators and the balanced terms of reordering & \(1/3\)\\
\bottomrule
\end{tabular}
\end{center}
Consequently \(\OPT-w(S_{\rm out})\le (1/8+8/100+1/3)\OPT/p<\OPT/p\). Lifting, clipping, geometric tests and reconstruction require no extra loss.

For the time estimate a saved entry costs \(O(k_i d_{i-1})\) bits for \(i>0\), since the paired grids have \(2^{O(d_{i-1})}\) lines and the exact indices of earlier exclusions are omitted. The current descriptors and trial masks cost \(O(k_i d_i+b\log n)\). There is only a constant number of exact lists in a trial. The local counter costs \(O(d_i)\) bits. Hence, up to polynomial bit factors, the logarithm of the time is at most
\begin{align}
 O\left(b\log n+\sum_{i=0}^{T}(k_i+1)d_i\right)
  &=O\left(b\log n+Pd(T+1)+d\right)\label{shortcount}\\
  &=O\left(p(1+\log B)^2\log n\right).\nonumber
\end{align}
Indeed \(k_i d_i=Pd\), \(P=O(p(1+\log B))\) and \(T+1=O(1+\log B)\). The word length and the bit costs of grid computations are covered by these bounds. This proves the transfer for the shorter hierarchy. Section~\ref{poly} treated the remaining case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cubic}]
Apply Theorem~\ref{polytheorem} with \(B\ge p\) as in Lemma~\ref{segmentbound}. The integer \(B\) has \(O(p)\) bits. We can first handle \(p>n\) by exhaustive search. For \(p\le n\), writing these bits only adds a polynomial factor in \(|I|\). Substitution gives \(p(1+\log B)^2=O(p^3)\) and \(1-1/p\ge 1-\varepsilon\), as claimed.
\end{proof}

\section{Using the size of a solution}\label{stack}
We record the exact source of the dependence on \(n\). It is important here that a branch of the computation does not have to remember every rectangle ever used as an exclusion.
\begin{lemma}[Storing cores instead of old identities]\label{forget}
In either algorithm only the current descriptor and the current trial need exact rectangle indices. A stored entry on the stack uses only its mask and the four grid coordinates of each exclusion core. Apart from a polynomial bit factor, the logarithm of the running time of the first algorithm is bounded by
\[
       O\big(p\log n+pd((1+\log d)^2+h)\big).
\]
In the second algorithm the corresponding bound in the large-instance regime is
\[
       O\big(p\log n+pd(1+\log B)^2\big).
\]
\end{lemma}
\begin{proof}
We recall the rule in Section~\ref{sec:dp}. Keep the extreme lines of the cores when coarsening. This uses at most \(O(b)\) extra lines per axis at an entry. Use the floor defined in Section~\ref{sec:dp}. The family used to generate the grid is
\[
    \widehat A=\{R: R\text{ is a remaining input rectangle strictly
                        inside the entry floor}\}.
\]
Compute \(F\), the threshold and all strip requests on \(\widehat A\). The bounding lines of the entry mask and the cores are known on the caller grid. In particular every choice of grid can be reconstructed without the index of any old exclusion. The same \(F\) occurs in the definition of \(u_A\) in the comparison. Rich strips themselves still use the retained witness rectangles.

Three facts justify this rule. First, every true candidate lies in \(\widehat A\), as each excluded core is contained in the actual excluded rectangle. Second, in the comparisons the floors are nested and sibling floors have disjoint interiors. This holds for the one-step and search-step assignments, for clipping and for changes of grid. For clipping one uses the closed two-dimensional pieces of the floor and adds the old cores back to each mask as exclusions. Thus the enlarged families inherit the strip bounds. Third, the optimum weights of the enlarged families still sum to at most \(\OPT\) at a fixed entry position, separately in the reference and actual trees. Consequently all threshold charges, including the rich-strip charges, are valid with the grids built from the floors.

At a push the program inspects an exact list and stores only its cores with the mask. The actual current descriptor retains its exact list. In particular the algorithm never restores an old list on return. A return continues on the region reached by that branch, with precisely its present exclusions transferred to the finer grid. Every actual transition still tests containment and disjointness with the true exclusions. At a pop only the identities of the current list and the caller grid are needed. The expanded candidate family is never used for crediting weight. Different histories that produce the same shortened stack and current descriptor therefore have identical permitted continuations. Soundness requires only the actual open-set tests even on trials whose floors are not nested.

The core coordinates cost \(O(b\log m_{i-1})\) bits per saved level \(i>0\) on the caller grid and are absorbed by the mask cost since \(b=O(k_i)\). A constant number of exact lists remain in a trial. This is why the exact lists contribute \(O(b\log n)\) just once in~\eqref{fullcount} and~\eqref{shortcount}. Substituting \(P\) in those two estimates gives the asserted bounds. The number of different indices ever seen along a path can still be large.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{smallopt}]
When \(t\le p\) enumerate subsets of size at most \(t\). Otherwise, with \(M\) the largest weight, discard weights below \(M/(8pt)\). In the particular optimum promised by the hypothesis this removes at most \(M/(8p)\). Its original weight was at most \(tM\). Track its surviving subset. No assumption on optimality of the subsets passed to descendants was used. The sum of the comparison bounds for threshold losses continues to use the unrestricted global \(\OPT\).

Take \(d\) to be the least power of two greater than \(\log(8pt^2)+1\), so \(d=O(\log t)\). This suffices for termination by halving. In the first algorithm take \(h=1+\lceil\log(pdL)\rceil\) to keep~\eqref{sizei} valid even for very small \(d\). For \(d\ge\sqrt{\log n}\) we have \(\log L=O(1+\log d)\). For \(d<\sqrt{\log n}\) the product \(d\log L\) is \(O(\log n)\). Lemma~\ref{forget} gives~\eqref{tboundq}.

If \(d<\sqrt{\log n}\), the entire extra term in the first time estimate of Lemma~\ref{forget} is \(O(p\log n)\), since \(\log p=O(d)\). If \(d<q^{10}\), then \(1+\log d=O(1+\log B)\) and the same estimate gives \(O(p\log n+pd(1+\log B)^2)\). In all other cases apply the truncated hierarchy. The previous absorption of \(\log L\) in \(O(D_*)\) is still valid, since \(\log L=O(1+\log d)\) and \(d\ge q^{10}\). The second estimate of Lemma~\ref{forget} gives the claimed bound with \(\log B=O(p)\).

Finally, if no bound is supplied, use the proxy \(F\) of Section~\ref{sec:dp} with all weights temporarily set to one. Clamping the result to \([2,n]\) gives a valid \(t\le\max\{2,L\alpha\}\). This replaces \(\log t\) by at most \(O(1+\log\max\{2,\alpha\}+\log L)\). If \(p>\alpha\), one can recognize this first by enumerating sets of size at most \(\min\{p,n\}\) and solving exactly in that case. Otherwise, when \(\log\max\{2,\alpha\}\ge\log L\) the replacement costs only constant factors. In the other case \(d=O(1+\log L)\), and the first algorithm costs \(|I|^{O(1)}n^{O(p)}\). This proves both estimates without knowing \(\alpha\).
\end{proof}

For instance,~\eqref{tbound} gives \(|I|^{O(1)}n^{O(p)}\) whenever \(\alpha\le n^{1/p^2}\). The general form~\eqref{tboundq} gives the same conclusion whenever
\[
   (\log\alpha)\big(1+\log p+(\log\log\alpha)^2\big)=O(\log n)
                 \qquad(\alpha\ge2).
\]
No promise on aspect ratios or weights enters these implications. The size bound in Theorem~\ref{smallopt} does not impose a cardinality constraint on the returned solution.

\section{Conclusion}\label{end}
The reduction uses the geometric dissection to choose an order of subdivisions in the proof. Only the smaller regions reached in that order need table entries. The exact choices still present in a subproblem occupy \(O(p\log n)\) bits. The larger cost comes from the grids saved at different levels.

Two questions concern the exponent directly. Can the grids of a branch be reconstructed from \(O(P\log n)\) bits in total? Can the sum of the \(W/k_i\) losses be bounded by \(O(\OPT/P)\) using the relation between successive subdivisions? Each change would remove one factor of \(1+\log B\) from the analysis in Section~\ref{finish}. A different route would be a smaller dissection bound for the three segments used to represent each rectangle.
\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249, Fine-grained complexity and algorithms for scheduling and packing.

\paragraph{Use of AI.}
The author directed the investigation. OpenAI's ChatGPT assisted with developing mathematical arguments, checking sources, preparing illustrations and drafting and revising the text. The transfer argument awaits independent verification.

\end{document}